\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=25mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,tikz,xcolor}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{fancyhdr,enumitem,needspace,titlesec,placeins}
\definecolor{navy}{HTML}{143652}
\definecolor{teal}{HTML}{006B66}
\definecolor{rust}{HTML}{A14B2D}
\colorlet{blueink}{navy}
\colorlet{greenink}{teal}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,
  bookmarksnumbered=true,bookmarksdepth=2,pdfencoding=auto,
  pdftitle={Computing twin-width under structural parameterizations},
  pdfauthor={Jakub Balab\'an},pdfsubject={Parameterized algorithms and complexity},
  pdfkeywords={twin-width, feedback edge number, bandwidth, pathwidth, treewidth}]{hyperref}
\titleformat{\section}{\Large\bfseries\color{navy}}{\thesection}{.65em}{}
\titleformat{\subsection}{\large\bfseries\color{navy}}{\thesubsection}{.7em}{}
\titleformat{\subsubsection}{\normalsize\bfseries}{\thesubsubsection}{.7em}{}
\setlist{itemsep=2pt,parsep=1pt,topsep=5pt,leftmargin=*}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\tww}{\operatorname{tww}}
\newcommand{\tw}{\operatorname{tw}}
\newcommand{\pw}{\operatorname{pw}}
\newcommand{\bw}{\operatorname{bw}}
\newcommand{\fen}{\operatorname{fen}}
\newcommand{\cc}{\operatorname{cc}}
\newcommand{\rd}{\operatorname{rdeg}}
\newcommand{\bd}{\operatorname{bdeg}}
\newcommand{\cP}{\mathcal P}
\newcommand{\cM}{\mathcal M}
\newcommand{\cD}{\mathcal D}
\newcommand{\pre}{\operatorname{Pre}}
\newcommand{\up}{\mathord{\uparrow}}
\newcommand{\B}{\mathcal B}
\newcommand{\into}{\longrightarrow}

\newcommand{\F}{\mathbb F}
\newcommand{\cA}{\mathsf A}
\newcommand{\cB}{\mathsf B}
\newcommand{\wval}{16\,383}

\newcommand{\schedAlphabet}{\mathcal C}
\newcommand{\bits}{\{0,1\}}
\newcommand{\cF}{\mathcal F}
\newcommand{\auxA}{\mathcal A}

\newcommand{\calD}{\mathcal D}
\newcommand{\calB}{\mathcal B}

\newcommand{\calL}{\mathcal L}

\newcommand{\red}{\mathsf r}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\resultloc}[1]{\ref{#1:main}&\pageref{#1:main}}
\title{Computing twin-width under structural parameterizations}
\author{Jakub Balab\'an}
\date{\today}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries\color{navy}Computing twin-width under\\[3pt]
   structural parameterizations\par}
  \vspace{9pt}
  {\large Jakub Balab\'an\par}
  \smallskip
  {\small \today\par}
\end{center}
\begin{abstract}
We study how the structure of the input graph affects the complexity of
finding an optimal contraction sequence. Parameterized by feedback edge
number, we compute twin-width exactly and construct an optimal sequence.
Parameterized by bandwidth, we construct a sequence of width at most
$3d+3$, where $d$ is the optimum. Exact computation is NP-hard even at
constant bandwidth. For graphs of constant pathwidth we show that
recognizing twin-width at most five is NP-complete. A separate reduction
gives, for an absolute constant $C$ and every sufficiently large fixed $t$,
an NP-hard gap between $Ct$ and $2^{t-1}$ at pathwidth bounded in terms
of $t$. Finally, we give a fixed-parameter algorithm for recognizing
twin-width at most two parameterized by treewidth. This yields polynomial-time
recognition on every graph class excluding a fixed biclique as a subgraph.
\end{abstract}

\section{Introduction}\label{sec:intro}

Two vertices are twins if every other vertex is adjacent to both or to
neither. Identifying twins loses no information about how the resulting
vertex is adjacent to the rest of the graph. Twin-width measures how far
one can relax this requirement and still reduce the graph to a single
vertex. Starting with the partition into singletons, we repeatedly merge
two parts. Two distinct parts are \emph{red-adjacent} if there is both
an edge and a nonedge between them. The width of a contraction sequence
is the largest number of red neighbors of any part at any step, and the
\emph{twin-width} $\tww(G)$ is the minimum width of such a sequence.

Bonnet, Kim, Thomass\'e and Watrigant introduced twin-width as a common
framework for algorithms on sparse and dense graphs~\cite{twwI}.
For instance, planar graphs and graphs of bounded clique-width have
bounded twin-width. Given a graph $G$, a contraction sequence of width
$d$, and a first-order sentence $\varphi$, their model-checking
algorithm decides whether $G\models\varphi$ in time
$f(d,|\varphi|)\,|V(G)|$. To apply this theorem to a graph given
alone, one must first find a suitable sequence. How much harder is it
to find an optimal sequence than to find one whose width is bounded
by a function of the optimum?

\subsection{Computing twin-width}

At width zero only twin contractions are allowed, and the graphs that
can be reduced in this way are precisely the cographs~\cite{twwI}.
At width one the red edges form a matching at every step. Bonnet
et al.~\cite{kernels} gave a polynomial-time algorithm for recognizing
graphs of twin-width at most one. Ahn et al.~\cite{ahn} subsequently
showed that these graphs are permutation graphs and gave a linear-time
algorithm that constructs a sequence of width at most one whenever
one exists.

The first hardness result came from Berg\'e, Bonnet and
D\'epr\'es~\cite{bbd}. They proved that distinguishing twin-width
four from five is NP-hard. Thus even a promise that the optimum is at
most five leaves exact computation NP-hard. Approximation poses a
different question, since a sequence of width five would suffice on
both sides of this distinction. A manuscript in Lax Archive gives an
exponential gap even when a contraction sequence is supplied as part
of the input~\cite[Theorem~A]{mw}. Koana and Kumabe~\cite{kk} showed
that for every fixed $D\ge 4$ it is NP-hard to distinguish twin-width
at most four from twin-width greater than $D$, even on sparse graphs
of large girth. In particular, a polynomial-time algorithm that always
outputs a sequence of width bounded by a computable function of the
optimum would imply $\mathrm P=\mathrm{NP}$.

\subsection{Structural parameterizations}

One can instead allow the running time to depend on a second measure
of the graph's structure. For a parameter $k$, we seek algorithms
running in time $f(k)n^{O(1)}$, with $f$ computable. For approximation
we ask that the output width depend only on $d=\tww(G)$. This distinction
matters even when $k$ bounds twin-width. For example, a long path has
twin-width at most one, but its treedepth grows with its length.
Figure~\ref{fig:hierarchy} summarizes the relationships among the
parameters and the complexity of exact computation.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  parameter/.style={draw, rounded corners, align=center, font=\small\bfseries,
    inner xsep=7pt, minimum height=8mm},
  fpt/.style={parameter, fill=green!25},
  hard/.style={parameter, fill=red!25},
  new result/.style={line width=1.5pt},
  bound/.style={-{Latex[length=2mm]}, semithick}
]
  \node[hard] (twin) at (0,0) {Twin-width~{\mdseries \cite{bbd}}};
  \node[hard] (clique) at (0,-1.15) {Clique-width~{\mdseries \cite{lax}}};
  \node[fpt] (nd) at (-4.2,-2.3) {Neighborhood diversity~{\mdseries \cite{stacs}}};
  \node[hard,new result] (tw) at (2.5,-2.3) {Treewidth~{\mdseries \cite{lax}}};
  \node[hard,new result] (pw) at (0.25,-3.45) {Pathwidth~{\mdseries \cite{lax}}};
  \node[fpt,new result] (fen) at (5.4,-3.45) {Feedback edge number~{\mdseries Thm.~\ref{fen:main}}};
  \node[fpt] (td) at (-1,-4.6) {Treedepth~{\mdseries \cite{snp}}};
  \node[hard,new result] (bw) at (3,-4.6) {Bandwidth~{\mdseries Thm.~\ref{band:main}}};
  \node[fpt] (vi) at (-1,-5.75) {Vertex integrity~{\mdseries \cite{gr}}};
  \node[fpt] (vc) at (-3.5,-6.9) {Vertex cover number~{\mdseries \cite{stacs}}};

  \draw[bound] (clique) -- (twin);
  \draw[bound] (tw) -- (clique);
  \draw[bound] (nd) -- (clique);
  \draw[bound] (pw) -- (tw);
  \draw[bound] (fen) -- (tw);
  \draw[bound] (td) -- (pw);
  \draw[bound] (bw) -- (pw);
  \draw[bound] (vi) -- (td);
  \draw[bound] (vc) -- (vi);
  \draw[bound] (vc) -- (nd);
\end{tikzpicture}
\caption{Structural parameters for computing twin-width. An arrow from $x$
to $y$ means that $y$ is bounded by a function of $x$. Colors refer to exact
computation. Green indicates fixed-parameter tractability and red indicates
NP-hardness at a constant parameter value. The pathwidth hardness result
also gives the treewidth and clique-width classifications. Thick outlines mark the parameters
for which this paper gives new results, including an FPT approximation for
bandwidth and FPT recognition of twin-width at most two for treewidth.}
\label{fig:hierarchy}
\end{figure}

\paragraph{From vertex cover to treedepth.}
Repeatedly deleting one of a pair of twins preserves twin-width.
For graphs of neighborhood diversity $k$ this leaves at most $k$
vertices, on which one can try all contraction sequences. The same
argument applies to a graph with a vertex cover of size $k$, since
vertices outside the cover have at most $2^k$ distinct
neighborhoods~\cite{stacs}.

Vertex integrity allows the deletion of a small set to leave components
of bounded size. Vertices in distinct components may have the same
neighbors in the deletion set and still fail to be twins. Balab\'an,
Ganian and Rocton obtained an FPT approximation under this
parameterization~\cite{later}. Ganian and Rocton~\cite{gr} then gave
an exact FPT algorithm for vertex integrity and an FPT approximation
for the more general parameter treedepth. Depian et al.~\cite{snp}
settled exact computation for treedepth through their general algorithm
for Strict NP.

\paragraph{Feedback edge number.}
A different way to restrict the input is to bound the number of edges
whose deletion leaves a forest. Even trees can have arbitrarily large
treedepth. Parameterized by feedback edge number, Balab\'an, Ganian
and Rocton~\cite{stacs,later} gave an FPT algorithm that constructs a
sequence of width at most $d+1$ and a linear bikernel for deciding
whether $d\le 2$. The additive error of one leaves open the possibility
that distinguishing consecutive values of $d$ is hard.

\paragraph{Pathwidth and treewidth.}
Passing from treedepth to pathwidth changes the complexity of the
problem. For every fixed approximation factor, a manuscript in Lax
Archive~\cite[Theorem~1]{lax} establishes NP-hardness on graphs of
bounded pathwidth, where the bound depends on the factor. The same
lower bound applies to treewidth and clique-width. It leaves two
questions. Does bounding the length of every edge in a linear layout,
as bandwidth does, permit a better approximation? And for which small
thresholds can we still recognize graphs of bounded twin-width
efficiently when a tree decomposition is available?

\subsection{Our results}

We give six results on these questions, summarized in
Table~\ref{tab:results}. Feedback edge number permits exact computation.
At bounded bandwidth we separate approximation from exact computation.
For pathwidth and treewidth we study how the complexity depends on the
target width and the gap between positive and negative instances.

\begin{table}[htbp]
\centering\small
\caption{Results for an input graph $G$ of twin-width $d$. In the fifth row
$t$ is fixed, $C$ is absolute and $Ct<2^{t-1}$.}\label{tab:results}
\medskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrr@{}}
\toprule
Parameter or restriction & Guarantee or hard distinction & Thm. & Page\\
\midrule
Feedback edge number & FPT, optimal sequence & \resultloc{fen}\\
Bandwidth & FPT, sequence of width $\le 3d+3$ & \resultloc{approx}\\
Bandwidth $\le 10^9$ & NP-hard, $d=16\,383$ vs.\ $16\,384$ & \resultloc{band}\\
Pathwidth $\le 3300$ & NP-hard, $d=5$ vs.\ $6$ & \resultloc{five}\\
Pathwidth $\le p(t)$ & NP-hard, $d\le Ct$ vs.\ $d>2^{t-1}$ & \resultloc{gap}\\
Treewidth & FPT, decision whether $d\le 2$ & \resultloc{two}\\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Feedback edge number.}
We remove the additive error of one. Our algorithm computes $d$ and
constructs an optimal contraction sequence in FPT time
(Theorem~\ref{fen:main}). The preprocessing of~\cite{stacs,later}
isolates a bounded core together with paths of unbounded length.
A sequence can use these paths to form new red adjacencies before
contracting the core. In Section~\ref{sec:fen} we treat width three
separately. We bound the structure of the intermediate trigraphs at
that width and compute a finite basis of successful inputs. At larger
widths we record which core vertices each outside component touches.
We show how to rebuild a component while respecting the red degree
already used at each attachment.

\paragraph{Bandwidth.}
We construct a sequence of width at most $3d+3$ in FPT time
parameterized by bandwidth (Theorem~\ref{approx:main}). We group the
vertices into consecutive blocks so that no edge skips a block.
Projecting an optimal sequence onto the blocks costs a factor of three
because a fragment can see only its own block and its two neighbors.
The additive term pays for fragments of a single part during a merge.
A dynamic program orders the moves on triples of consecutive blocks.
To obtain a layout from the graph alone we use the algorithm of
Chudnovsky, Lokshtanov and Nevo~\cite{cln}.

In contrast, distinguishing $d=\wval$ from $d=16\,384$ is NP-hard
even given a layout of bandwidth at most $10^9$ and a sequence of
width $16\,384$ (Theorem~\ref{band:main}). In the reduction, two
tracks traverse the layout at different speeds. Although each edge
is short, a contraction comparing the tracks can simultaneously test
literals in different rows of a formula. The gap of one at a fixed
optimum rules out an FPT approximation scheme unless
$\mathrm P=\mathrm{NP}$.

\paragraph{Pathwidth.}
We show that recognizing twin-width at most five is NP-complete even
given a path decomposition of width at most $3300$ and a contraction
sequence of width at most six (Theorem~\ref{five:main}). The reduction
uses a small fence to keep auxiliary vertices fixed while a formula
is tested. Sharing fences allows us to lower the threshold to five
at the cost of allowing large degrees.

We also obtain an exponential gap at bounded pathwidth
(Theorem~\ref{gap:main}). For an absolute constant $C$ and every
sufficiently large fixed $t$, distinguishing $d\le Ct$ from
$d>2^{t-1}$ is NP-hard at pathwidth bounded in terms of $t$.
We adapt the recursive schedules of~\cite{lax}, routing the tests along
two walks in a tree and grouping completed vertices according to their
remaining neighbors. This keeps the width on positive instances linear
in the number of bits in a test. The gap rules out even an XP algorithm
parameterized by pathwidth with approximation ratio $2^{o(d)}$, unless
$\mathrm P=\mathrm{NP}$.

\paragraph{Treewidth.}
We give an FPT algorithm parameterized by treewidth for deciding
whether $d\le 2$ (Theorem~\ref{two:main}). We combine the cuts of
Bonnet and Chang~\cite{bc} with an algorithm for deleting redundant
components at a small separator. Projecting a sequence onto the
remaining vertices is easy. Extending it back is the central issue,
because components with the same behavior at the separator can have
different internal graphs. By the treewidth bound of Bergougnoux
et al.~\cite{sparse}, the algorithm yields polynomial-time recognition
of twin-width at most two on every graph class excluding a fixed
biclique as a subgraph, including planar graphs.

\paragraph{Reading guide.}
Section~\ref{sec:prelim} fixes the common notation. Each of the six
subsequent sections states its main theorem first. The two reductions
in Sections~\ref{sec:band} and~\ref{sec:five} share a logical idea
but use different graphs. Section~\ref{sec:gap} is independent of
both. Section~\ref{sec:two} gives the recognition algorithm before
proving the dynamic programming theorem on which it relies.

\paragraph{AI assistance.}
OpenAI's ChatGPT and Codex were used to develop the constructions and
proofs, perform finite checks on parts of the arguments, and prepare
the manuscript.

\section{Preliminaries}\label{sec:prelim}

Graphs are finite, simple and undirected unless otherwise specified.
We write $n=|V(G)|$, $[n]=\{1,\ldots,n\}$, and use base-two logarithms.
The graph $G-X$ is induced by $V(G)\setminus X$. The open neighborhood
$N(X)$ consists of the vertices outside $X$ having a neighbor in $X$,
and $N(v)=N(\{v\})$. We write $\cc(G)$ for the number of connected
components, with $\cc(\varnothing)=0$. Local indices, including the
indices of bits of a word, are specified in each construction.

\subsection{Contractions and restrictions}

We use the partition description of twin-width~\cite{twwI}.
For disjoint nonempty sets $A,B$ of vertices, the rectangle $A\times B$
of the adjacency matrix is \emph{empty}, \emph{complete} or \emph{mixed}.
Represent these relations by $0$, $1$ and $\red$, respectively.
A partition gives a \emph{trigraph} with the parts as vertices.
An empty rectangle gives no edge, a complete one gives a black edge,
and a mixed one gives a red edge. The \emph{support} consists of the
black and red edges together. Degrees, paths and connected components
of a trigraph refer to its support unless a color is specified.
Write $\rd(v)$ and $\bd(v)$ for the numbers of red and black neighbors.
A vertex with no black neighbor is \emph{fully red}.

A \emph{contraction} replaces two distinct parts $A,B$ by $A\cup B$,
whether or not they are adjacent. For each third part the two old
relations determine the new one. Interpret $0,1,\red$ as the sets
$\{0\},\{1\},\{0,1\}$ and take their union. The same rule allows us to
start from any trigraph. In particular, merging two fully red vertices
takes the union of their support neighborhoods, excluding the operands,
and cannot increase the red degree of any third vertex.

A \emph{contraction sequence} starts at singletons and ends with one
part, joining two parts in each step. Its width is the largest red
degree in any state, including the initial one. A \emph{$d$-sequence}
has width at most $d$. The minimum width is $\tww(G)$, taken to be
zero for the empty graph. A \emph{prefix} may stop at any partition.
We freely identify a current part with the corresponding trigraph
vertex. Its descendant at a later time is the unique part containing it.

\begin{lemma}[Restriction and witnesses]\label{pre:restrict}
Restricting a sequence to an induced subtrigraph and omitting
repetitions never increases its width. If a part contains $u,v$ and
another part contains a vertex adjacent to exactly one of them in the
original graph, the two parts are red neighbors. They remain so until
their descendants coincide.
\end{lemma}
\begin{proof}
Intersect every part with the retained vertex set and discard empty
intersections. Each surviving step is a binary union. The set of
entries in a restricted rectangle is a subset of the original set,
so any red pair comes from an original red pair. Conversely, enlarging
a rectangle preserves both entries of any mixed subrectangle.
The two adjacencies of the distinguishing vertex supply such a pair
of entries.
\end{proof}

Consequently twin-width is the maximum over connected components.
For the upper bound contract the components independently and join
their final vertices at width zero. A sequence of $n-1$ merges is a
polynomial-size certificate verifiable by the union rule, which gives
membership in NP for each recognition problem below.

\subsection{Structural parameters and complexity}

The \emph{feedback edge number} $\fen(G)$ is the minimum number of
edges whose deletion leaves a forest. A spanning forest shows that
$\fen(G)=|E(G)|-|V(G)|+\cc(G)$. A \emph{layout} is a bijection
$\pi:V(G)\to[n]$. Its bandwidth is the largest $|\pi(u)-\pi(v)|$
over edges $uv$, or zero if there is no edge. The least such value
over all layouts is the \emph{bandwidth} $\bw(G)$.

A \emph{tree decomposition} consists of bags of vertices indexed by
a tree. Each vertex occurs in a nonempty connected set of bags, and
some bag contains both endpoints of each edge. Its width is the
maximum bag size minus one. Minimizing this width gives the
\emph{treewidth} $\tw(G)$, and restricting the tree to a path gives
the \emph{pathwidth} $\pw(G)$. We use
\[
  \tw(G)\le \pw(G)\le \bw(G),\qquad \tw(G)\le \fen(G)+1 .
\]
For the bandwidth bound slide a window of $\bw(G)+1$ vertices along
a layout. For the last bound start with a width-one decomposition of
a spanning forest and put one endpoint of each omitted edge in every bag.

An algorithm is \emph{fixed-parameter tractable} (FPT) in $k$ if it
runs in time $f(k)n^{O(1)}$ for a computable function $f$. An XP
algorithm allows the exponent of $n$ to depend on $k$. We use
\emph{para-NP-hard} when the problem remains NP-hard under a constant
bound on the parameter. All hardness results are under polynomial-time
many-one reductions. Sections~\ref{sec:band} and~\ref{sec:five} start
from 3-SAT and Section~\ref{sec:gap} from the strongly NP-complete
3-Partition problem~\cite{gj}.

For an approximation returning a sequence, its width is an upper
bound on $d=\tww(G)$. A guarantee $g(d)$ requires this width to be at
most $g(d)$. For a numerical approximation we require an output in
$[d,g(d)]$. Thus a hard distinction between $d\le a$ and $d>b$
excludes any such guarantee with $\max_{0\le i\le a}g(i)\le b$ in
polynomial time unless $\mathrm P=\mathrm{NP}$. The same implication
holds for XP time whenever the parameter is bounded by a constant
on the instances of this distinction.

\FloatBarrier
\Needspace{12\baselineskip}
\section{Exact computation parameterized by feedback edge number}\label{sec:fen}

\begin{theorem}\label{fen:main}
There is a computable function $f$ such that, given an $n$-vertex
graph $G$ of feedback edge number $k$, one can compute its twin-width
and an optimal contraction sequence in time $f(k)n^{O(1)}$.
\end{theorem}

\subsection{Reduction to a core with attached paths}\label{fen:start}

By Lemma~\ref{pre:restrict} we may work component by component.
First test for width zero by contracting twins. Then use the
constructive algorithms for thresholds one~\cite{ahn} and
two~\cite[Theorem~1]{stacs}. If one of these tests succeeds, the
first successful test returns an optimal sequence.

For a remaining connected component, apply the exact preprocessing
of Balab\'an, Ganian and Rocton~\cite[Theorem~17 and Corollary~21]{stacs},
also summarized in~\cite[Theorem~12]{later}. We obtain a connected
trigraph with the same optimum, and sequences lift in polynomial time.
It consists of
\begin{itemize}
\item a core $H$ on $h\le 16k+24\cdot 4k=112k$ vertices and
\item $p\le 4k$ disjoint red paths outside $H$. Each path has its
two ends joined by red edges to two distinct vertices of $H$.
Each core vertex incident with a path is fully red and has just one
neighbor outside $H$. There are no other outside edges. The distinct attachments also
follow directly from the construction of the tidy path in
\cite[Lemma~20]{stacs}, where the two new connectors are $u_3$
and $u_{n-2}$ for $n>6$.
\end{itemize}
Here and below, the size of such a path counts its vertices outside
$H$. A path of size one has both attachments at the same outside
vertex. If there are no paths, use exhaustive search on the core.
The argument also allows taking any subset of the paths into the
core. We use $h,p$ for the current sizes unless stated otherwise.

Shortening a path to any positive size can be done by consecutive
unions of its internal vertices, with no increase of the width above
the larger of two and the initial maximum red degree. Thus a bound
$D_0=h+p+2$ on the optimum suffices, using the initial sizes, by
shortening all paths to size one and finishing arbitrarily. We can
test thresholds in increasing order and stop at the first success.

\paragraph{Why two cases arise.}
At width three, two nonadjacent fully red degree-two vertices with
disjoint neighborhoods cannot be joined. This restriction
bounds the complexity of intermediate supports. At width four the
same union becomes available, allowing long red paths to supply
arbitrary prescribed connections. We use this operation to rebuild the
components outside the core. At a core vertex with no slack we keep
careful track of the number of incident components.

\subsection{Width three}\label{fen:sec:three}

In this subsection assume the initial maximum red degree is at most
three, rejecting otherwise. For threshold two one can impose red degree at most two throughout
the search below, with the same argument. For a connected trigraph $J$ let $B(J)$ be the vertices
incident with black edges, and put
\[
 \rho(J)=|E(J)|-|V(J)|+1,\qquad
 b(J)=|B(J)|+\cc(J-B(J)).
\]
Here $E$ denotes support edges and $\cc(\varnothing)=0$.
The number $b$ counts the blocks of a partition consisting of the
singleton vertices of $B$ and the components of $J-B$.

\begin{lemma}\label{fen:potential}
If the initial trigraph $J_0$ admits a 3-sequence, it admits one in
which $\rho+b$ never increases.
\end{lemma}
\begin{proof}
A leaf joined by a red edge to a fully red vertex can be absorbed
into that vertex. This gives exactly the induced trigraph obtained
by deleting the leaf. Its remaining sequence exists by restriction.
Always exhaust this rule before choosing any other step from a
successful continuation. This is an existence argument.

The partition defining $b$ can only coarsen under a contraction,
in the sense that the image of each old block is contained in a
new block. Indeed a fully red vertex has a fully red image, and a
connected set has connected image. In particular $b$ drops if two
vertices in different blocks are joined.

For operands $x,y$ the change in $\rho$ is
\[
 1-\mathbf 1_{xy\in E(J)}-|N_J(x)\cap N_J(y)|.
\]
If positive, it is one, and the operands are nonadjacent with
disjoint neighborhoods. If either operand belongs to $B$ they
belong to different blocks. Otherwise both are fully red. The
new red degree is then $\deg(x)+\deg(y)\le3$. Since the graph is
connected, at least one is a leaf. The leaf rule was exhausted,
so its neighbor is in $B$. The leaf is a singleton component of
$J-B$, again giving a drop in $b$. Leaf absorptions themselves do
not increase $\rho$. This proves the claim.
\end{proof}

\begin{lemma}\label{fen:special}
There are computable bounds $D,M$ in terms of $h,p$ such that a
positive instance admits a 3-sequence in which every trigraph has
maximum support degree at most $D$ and at most $M$ vertices that
are not fully red of degree two.
\end{lemma}
\begin{proof}
Use the sequence just constructed. We have $|B|\le h$, since
black edges can only survive between images of black endpoints.
Take $D=h+3$. Initially $\rho\le\binom h2+p+1$, and $b\le4h+1$,
since if $B\ne\varnothing$ every component of $J-B$ has a red
edge to $B$. Set $R=\binom h2+p+4h+2$. Lemma~\ref{fen:potential}
gives $\rho\le R$.

Right after exhausting the leaf rule at most $4h$ leaves remain.
They either lie in $B$ or are red neighbors of $B$. One arbitrary
step creates at most $D+1$ new leaves, since only common neighbors
can lose degree apart from the operands. A leaf absorption cannot
increase the leaf count. Initially every leaf is in $H$. Hence
$L=4h+D+1$ bounds the number of leaves even during pruning.
For a connected support of order at least two,
\[
 \sum_{\deg(v)\ge3}(\deg(v)-2)=2\rho-2+\#\{\text{leaves}\}.
\]
Thus $M=h+2L+2R+1$ works, including the singleton case.
\end{proof}

\subsubsection{Effective backward search}

Let $\cD$ consist of all connected trigraphs of maximum red degree
at most three satisfying the two bounds $D,M$. Work up to isomorphism.
Call a fully red vertex of degree two \emph{ordinary}. Put
$V\preceq U$ if $U$ is obtained from $V$ by subdividing red edges
having at least one ordinary endpoint, using red paths. We allow
zero subdivisions. This order is transitive, since the eligibility
of old edges is unchanged off a subdivision and every newly created
edge on it is eligible. An expansion can be undone at width three
by absorbing the new vertices successively into an ordinary endpoint.
No support degree increases, and the intermediate graphs stay in
$\cD$. In particular, success is upward closed in this order.

\begin{lemma}\label{fen:wqo}
The order $\preceq$ on $\cD$ is a well-quasi-order. For a fixed finite
$V$, testing $V\preceq U$ and finding the shortening sequence takes
$g(D,M,|V|)\,|U|^{O(1)}$ time for a computable $g$.
\end{lemma}
\begin{proof}
Mark all nonordinary vertices. If there are none, the graph is a
red cycle and comparison is by length. Otherwise suppress the
ordinary chains to obtain a multigraph on the marked vertices.
Record black edges, direct red edges and red chains with at least
one interior vertex as distinct types. Loops and parallel chains
are retained. A chain returning to the same mark has at least two
interior vertices. There are finitely many such skeletons, by the
degree and mark bounds. In each skeleton chain lengths are compared
coordinatewise, permitting all isomorphisms of the skeleton with
its edge types. This is exactly the defined order, since subdivision
preserves the marks and the edge types. Dickson's lemma~\cite{dickson} gives the
well-quasi-order. Extracting the skeleton and enumerating its bounded
set of possible identifications gives the algorithm and the actual
chains to shorten.
\end{proof}

Write $T\into U$ for one legal contraction with both endpoints in
$\cD$, and use $\up$ for upward closure within $\cD$. To make the
backward search effective we need the following size bound.

\begin{lemma}\label{fen:inverse}
For $V\in\cD$, the set $\up\pre(\up\{V\})$ is generated by
the trigraphs $T$ admitting a step $T\into U$ with $V\preceq U$ and
\[
 |T|\le 1+|V|+(2D+3)|E(V)|.
\]
\end{lemma}
\begin{proof}
Fix $T\into U$ and an expansion of $V$ giving $U$. Let $w$ be the
new vertex of this step. If an edge of $V$ has more than $2D+3$
new internal vertices, two consecutive new vertices $a,b$ lie
outside $N_U[w]$. Indeed at most $D+1$ positions are forbidden,
and with no consecutive allowed positions at most $D+2$ more
positions are possible.

Both $a,b$ are unchanged ordinary vertices of $T$, since neither
is adjacent to $w$ in $U$. Their other neighbors are distinct,
as they lie on the expansion of a single nonloop edge. Contract
$a,b$ in both graphs. This commutes with the given union, giving
$T'\into U'$ with $V\preceq U'$. The merged vertex is ordinary,
so $T'\preceq T$. The degree and mark bounds are preserved. Repeat
until the displayed bound holds. This proves generation, and the
reverse inclusion is immediate.
\end{proof}

Start with the singleton as the only generator. For the current
finite list $\B$ of generators compute generators of
\[
 \up\B\ \cup\ \up\pre(\up\B)
\]
by Lemma~\ref{fen:inverse}, enumerating all trigraphs up to its size
bound for each generator, and all their legal unions. Retain the
minimal elements. Stop when the upward closure is unchanged.
There cannot be infinitely many strict increases. Picking one
new element from each such increase would give an infinite sequence
with no earlier element below a later one, contrary to
Lemma~\ref{fen:wqo}.

Every generated element has a 3-sequence, by first undoing expansions
and then taking the recorded transition to an earlier upward closure.
Conversely the fixed point contains everything that reaches the
singleton inside $\cD$, by backward induction. Lemma~\ref{fen:special}
makes this complete for the input. All the saturation work depends
only on $h,p$. Testing the input against the computed generators
has fixed-parameter cost by Lemma~\ref{fen:wqo}. Storing witnesses by
iteration, including those for generators later discarded, recovers
an actual sequence. This finishes the width-three algorithm.

\subsection{Widths at least four}\label{fen:sec:four}

Fix $d\ge4$. For a given core $H$ we first ask whether \emph{some}
choice of positive path sizes works. A finite reachability test
answers this question. Subsection~\ref{fen:sec:actual} then handles prescribed
sizes by moving short paths into the core. The finite system refines
the idea of recording only decisive information from a sequence
in Section~6 of \cite{stacs}.

\subsubsection{The finite system}\label{fen:sec:system}

The current core $K$ consists of the parts meeting $H$. Record the
trigraph on these parts. All other parts are called outside vertices.
They and their neighbors are fully red. Indeed each original outside
vertex has only red edges, and each original neighbor of an outside
vertex is fully red. These properties persist on taking images.
Record a multiset $\cM$ with one entry per connected component
of the graph on outside vertices. Its entry $S$ is the nonempty
set of its neighbors in $K$. Two components with the same set
contribute two entries. Put
\begin{equation}
 c(a)=\#\{S\in\cM:a\in S\},\qquad
 \rd_K(a)+c(a)\le d\quad(a\in K).                         \label{fen:eq1}
\end{equation}
The inequality is necessary, since distinct components give distinct
red neighbors. We require \eqref{fen:eq1} at every vertex. In addition every vertex with
$c(a)>0$ must have $\bd_K(a)=0$. These requirements define
admissibility. One may label the vertices of $K$
by the partition they induce on $H$. There are at most $dh$ entries,
so the state space is finite and effectively enumerable.

The initial state is $H$ with one two-element set per path. Reject
if the initial state is inadmissible. The goal has a singleton core
and no entries. Use the following transitions, always checking the
destination state.

\paragraph{I. Two core vertices.}
Contract them in $K$ by the usual trigraph rule. Replace each entry
by its image as a set, retaining multiplicities of entries.

\paragraph{II. Joining outside components.}
Replace two entries $S,T$ by one entry $S\cup T$.

\paragraph{III. Absorbing an outside vertex.}
Choose a core vertex $u$, one entry $S$, a subset $A\subseteq S$
and a list $B_1,\ldots,B_r$ of subsets of $S$, possibly empty sets.
The list itself may be empty. Require
\begin{align}
 A\cup\bigcup_{i=1}^r B_i &= S,\qquad |A|+r\le d,             \label{fen:eq2}\\
 \rd_K(a)+c(a)-1+\mathbf 1_{a\in A}
       +\#\{i:a\in B_i\}&\le d\qquad(a\in S).                \label{fen:eq3}
\end{align}
Replace $S$ by the $r$ entries $B_i\cup\{u\}$. In $K$, turn all
edges incident with $u$ red and add red edges from $u$ to the
vertices of $A\setminus\{u\}$, keeping all other relations unchanged.

\begin{lemma}\label{fen:necessary}
If the input has a $d$-sequence, its initial state reaches the goal.
\end{lemma}
\begin{proof}
Project the sequence onto the data just defined. A core union gives
I. An outside union inside one component leaves the state unchanged.
A union across components gives II. For the remaining case let $v$
be the outside vertex absorbed by $u$, and $C$ its component. Take
$A=N(v)\cap K$. The components of $C-v$ have core neighbor sets
$B_i$ before the step. Each has a neighbor of $v$, giving \eqref{fen:eq2}.
For $a\in S$ every such component touching $a$ costs a distinct
neighbor, as does $v$ when applicable. This gives \eqref{fen:eq3}. After the
union every one of these components touches the image of $u$,
and the core colors change exactly as in III. This proves necessity.
\end{proof}

The difficulty in sufficiency is that an entry records just one unit
at each incident core vertex, even if a future step needs several
distinct contacts. We next prove that a sufficiently subdivided tree
can supply precisely the contacts in \eqref{fen:eq3}.

\subsubsection{Rebuilding one outside component}\label{fen:sec:trees}

Think of a red tree with formal leaves called \emph{terminals}.
Each terminal is identified with a prescribed fully red core vertex.
All other vertices are outside. We allow distinct formal leaves at
the same core vertex when explicitly indicated. The tree is first
understood before making those identifications. With at least two
terminals, all leaves are terminals and all branch vertices have
degree three. With one terminal, use a path from it to a free leaf.
The \emph{lengths} are the numbers of edges on the maximal chains
between leaves and branch vertices. For two terminals there is just
one length. All lengths will be sufficiently large. Let $W$ be the set of its vertices other than formal terminals.
The only edges leaving $W$ are the prescribed tree attachments.
All vertices outside $W$ are fixed, including the actual terminals.
A fixed vertex may absorb vertices of $W$, but distinct fixed
vertices must stay distinct. All relations between fixed vertices
must be preserved. In the initial trigraph $J$ put
\[
  f_a=\big|N_J(a)\setminus W\big|.
\]
This counts every fixed neighbor of $a$, including other terminals
and neighbors in other outside components. All these edges are red,
since $a$ is fully red.

\begin{lemma}[Rebuilding]\label{fen:rebuild}
Let $Q$ be a fixed nonempty connected red graph on new vertices.
Specify one or
more neighbors in $Q$ for each terminal, counting a total of $m_a$
requested contacts at core vertex $a$. Assume for now that terminal
labels are distinct. Suppose
\begin{enumerate}
\item each vertex of $Q$ has degree at most $d$ including the
specified contacts, and
\item at each actual terminal $a$, we have $f_a+m_a\le d$.
\end{enumerate}
For all sufficiently large lengths, if $J-W$ has maximum red degree
at most $d$, there is a partial contraction sequence of width at
most $d$ to $J-W$ together with $Q$ and exactly the specified red
attachments. The required lengths are computable.

The conclusion also holds for repeated terminal labels if every
formal terminal requests just one contact. In this case bound the
contacts at the core by their number before identification, so
$m_a$ is the number of formal terminals labeled $a$. Count the
formal contacts separately also in the degree bound at $Q$.
Coincident edges in the result are taken just once.
\end{lemma}

\begin{proof}
All unions below are between fully red vertices. Thus a bound on
the new degree suffices for each step. Until the last stage no
fixed vertex participates. We first construct the target beside the
original tree and then remove the residual tree by contractions.

\paragraph{Producing a branch.}
On a degree-two chain take a segment $z_0,\ldots,z_{2t}$,
$t\ge2$, all of whose vertices have degree two. Join $z_0,z_{2t}$
and then $z_i,z_{2t-i}$ in order for $1\le i<t$. The first
union has degree at most four. Each later union has a common
neighbor and degree at most three. The segment is replaced by a
single vertex on the chain with a pendant path of length $t$.
Shorten further if needed. This operation is also available on a
long pendant path, strictly before its leaf.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=.68cm,y=.58cm,>=Stealth,font=\small]
\draw[navy,thick] (-1,0)--(7,0);
\foreach \i in {0,...,6}{\fill[navy] (\i,0) circle(2.2pt);}
\foreach \i in {0,1,2}{
\pgfmathtruncatemacro{\j}{6-\i}
\draw[rust,thick] (\i,.12) to[bend left=47] (\j,.12);}
\node[below] at (0,0) {$z_0$};
\node[below] at (3,0) {$z_3$};
\node[below] at (6,0) {$z_6$};
\draw[->,teal,thick] (7.8,.4)--(9.2,.4);
\draw[navy,thick](10,0)--(15,0);
\draw[teal,thick](12.5,0)--(12.5,2.4);
\fill[navy](12.5,0) circle(2.2pt);
\foreach \i in {.8,1.6,2.4}{\fill[teal](12.5,\i) circle(2.2pt);}
\node[below] at (12.5,0) {$z_0=z_6$};
\node[right] at (12.5,2.4) {$z_3$};
\end{tikzpicture}

{\small Folding a segment with $t=3$. The arcs indicate unions in
order from the outside in.}
\end{minipage}\end{center}

Consequently a sufficiently long pendant path at a fixed root can
produce any prescribed finite rooted subcubic tree with one edge
out of the root. Follow the initial stem until its first branch,
fold a segment there to provide one child path, and use the
remaining suffix for the other. Apply induction to the two child
paths, allocating their required lengths in advance. A simple stem
needs only shortening. Similarly one can produce a subdivision of
any connected subcubic graph with a designated degree-one root.
Take a spanning tree and replace each nontree edge by two leaf
edges at its endpoints, so that no degree increases. After growing
the tree, identify the two new leaves for each edge. This places
one subdivision vertex on that edge. All lengths and the resulting
subdivision can be fixed in advance.

Here is an explicit length calculation. In the rooted tree with the
two stubs per nontree edge, $F(v)$ counts a sufficient number of
path vertices to grow the subtree at $v$, starting just beyond the
parent. For a leaf, one child $b$, and two children $b,c$,
respectively, take
\[
  F(v)=1,\qquad 1+F(b),\qquad 1+2\max\{2,F(b)\}+F(c).
\]
In the last case the first $2\max\{2,F(b)\}+1$ vertices form the
folded segment. Its last vertex still has a successor since
$F(c)\ge1$. The folded arm supplies $b$ and the suffix supplies
$c$. Surplus vertices of a pendant path can always be removed at
its free end.

\paragraph{Reducing to a subcubic target.}
For each formal terminal introduce a leaf $x_i$ of a new connected
graph $X$. If its terminal requests just one neighbor $q$, attach
$x_i$ to the piece representing $q$. If it requests $m\ge2$
neighbors, use a binary tree rooted next to $x_i$ with $m$ outgoing
edges to the requested pieces. More precisely, the tree has
$m-1$ internal vertices with two children each, counting an outgoing
edge to a piece as a child edge. Call this the distribution tree.
For each $q\in Q$ with $k$ incidences, counting the formal contacts,
use one vertex if $k\le3$. If $k>3$, use a path of $k-2$ vertices
with two incidences at either end and one at each internal vertex.
Join the prescribed pieces by edges. The resulting $X$ is
subcubic, the $x_i$ are leaves, and $X-\{x_i:\text{all }i\}$
is connected. In particular the $Q$ pieces are connected without
using any terminal.

\paragraph{Growing $X$.}
Let $X^*$ be the subdivision prescribed above. Let $b$ be the
unique child of $x_1$ in the tree with the extra leaf edges used
to build $X^*$. Put
\begin{equation}
 t=\max\{2,F(b)\},\qquad
 \lambda=2t+|V(X^*)|+5 .                                      \label{fen:eq4}
\end{equation}
It suffices for every source chain to have length at least
$\lambda$. With two or more terminals, fold $2t$ edges starting
at the neighbor of terminal 1. This produces $x_1$ with a pendant
path of length $t$. Grow $X^*$ there. For each $i>1$ join the
new leaf $x_i$ to the old degree-two neighbor of terminal $i$,
at cost at most three. The residual tree between the $x_i$ has
lost at most $2t+2$ edges on any chain, even with both terminals
on one chain. Its lengths are at least $\lambda-2t-2=|V(X^*)|+3$.
Each $x_i$ now has one edge to its terminal, one into
$X^*$ and one into the residual tree. With just one terminal,
keep the first edge to $x_1$ and grow $X^*$ on the remaining
pendant path. There is then no residual tree.

\paragraph{Removing the residual tree.}
While there are at least three leaves, take two leaves $x_i,x_j$ of the residual tree with
the same first branch $w$. To find such a pair, suppress degree-two
vertices and take an endpoint of a longest path. Its neighbor
has another leaf neighbor, since a longer side branch would give
a longer path. Let
$z_0=x_i,z_1,\ldots,z_s=x_j$ be a simple path in $X^*$.
Its interior avoids all other $x$'s, since they are leaves of $X^*$.
Shorten the $x_j$--$w$ chain to one edge and the $x_i$--$w$
chain to $s$ edges, calling the latter
$p_0=x_i,p_1,\ldots,p_s=w$.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1.02cm,y=.85cm,font=\small,>=Stealth]
\draw[teal,very thick](0,0)--(5,0);
\foreach \i in {1,2,3,4}{
 \fill[teal](\i,0) circle(2.2pt);
 \node[below,teal] at (\i,0) {$z_{\i}$};
 \fill[rust](\i,1.25) circle(2.2pt);
 \node[above,rust] at (\i,1.25) {$p_{\i}$};
 \draw[->,navy,dashed](\i,1.09)--(\i,.13);}
\draw[rust,thick](0,0)--(1,1.25)--(5,1.25)--(5,0);
\draw[rust,thick](5,1.25)--(6.3,1.75);
\draw[navy,thick](-.75,-.4)--(0,0) (5,0)--(5.75,-.4);
\foreach \i in {0,5}{\fill[navy](\i,0) circle(2.5pt);}
\fill[rust](5,1.25) circle(2.5pt);
\node[left] at (0,.18) {$x_i$};
\node[right] at (5,.18) {$x_j$};
\node[above,rust] at (5,1.25) {$w$};
\node[right,rust] at (6.3,1.75) {remaining tree};
\draw[->,navy,dashed](5.13,1.09) to[bend left=28](5.13,.14);
\end{tikzpicture}

{\small Absorb the upper path into the lower one from left to right.
At the last union $x_j$ inherits the remaining tree.}
\end{minipage}\end{center}

For $l=1,\ldots,s-1$ identify $p_l$ with $z_l$. Just before
this step, $p_l$ still has degree at most two and $z_l$ has
degree at most three. Before step $l$, no interior target
vertex except possibly $z_{l-1}$ has a temporary edge to the
unprocessed path. The operands share the preceding vertex,
giving degree at most
$2+3-1=4$. This removes the previous temporary edge, leaving only
the one from the new vertex to $p_{l+1}$. The restriction to
the target stays unchanged. Finally $w$ and $x_j$ are adjacent,
each has degree at most three, and they share the preceding
neighbor. Their union has degree at most $3+3-2-1=3$. The
third edge at $w$ replaces the edge from $x_j$ to $w$.
Thus $X^*$ is unchanged,
$x_i$ is no longer in the residual tree, and $x_j$ has inherited
the untouched long chain from $w$ to the rest. The argument works
also when $s=1$. At two leaves shorten the remaining path to the
length of a simple path between its ends in $X^*$, and identify
the interior vertices in order in the same way. This removes
the last residual edges, including any duplicate edge in the
simple support.

\paragraph{Finishing.}
Erase subdivisions by merging their degree-two vertices along the
corresponding edges. Each such union has degree at most the degree
of the endpoint it extends. For every $Q$ piece of degree $k>3$,
contract the path in order. A prefix of $l$ vertices has at most
$l+2\le k$ incident edges. No other degree increases. Finally
absorb each $x_i$ and its distribution tree, if present, into its
terminal. First absorb $x_i$, then take parents before children.
The current edges out of the absorbed portion toward the target
correspond to disjoint nonempty sets of requested incidences.
Thus the terminal has degree at most $f_a+m_a$, including while
other terminals are being processed. No absorbed vertex sees a
different fixed vertex, so no relation between fixed vertices changes.

For repeated labels and just one contact per formal terminal,
perform the construction first with distinct formal leaves.
Identifying those leaves in advance can only decrease the number
of distinct neighbors of each outside part. At the core the
number of contacts throughout is at most their original multiplicity.
The last absorptions of $x_i$ into their common terminal introduce
no further neighbors beyond this budget. This proves the stated
variant. All length choices above involve finite constructions
and can be computed before the first union.
\end{proof}

\paragraph{A necessary detail about fixed neighbors.}
For $d=4$, let the fixed red edges be $ab,ac,ae$ and let the
source tree be an arbitrarily long $a$--$b$ path with formal
terminals $a,b$. Ask for the edge $q_1q_2$ with contacts $aq_1$,
$aq_2$ and $bq_1$. The initial maximum red degree is four.
Counting only fixed neighbors outside the \emph{vertex set of the
formal tree} would give $2+2=4$ at $a$, missing $b$. In fact the
target has degree five at $a$. Our condition gives $f_a+m_a=3+2$
and excludes this instance. This distinction matters even with
two terminals and a connected target.

\subsubsection{Realizing the transitions}

For each nonempty entry $S$, fix a subcubic tree as above with one
terminal for each element of $S$. Use the single path for one or
two terminals. A representative of a state attaches disjoint
copies of these trees at the specified core vertices. Its minimum
length is the minimum over all its tree chains, with value
$+\infty$ for an empty multiset. We require length at least three,
so each contact counted in \eqref{fen:eq1} is a different outside vertex.

\begin{lemma}\label{fen:transition}
For every transition between admissible states and every required
minimum length $L\ge3$ in the destination, a computable minimum
length in the source suffices to realize the transition at width
$d$ and obtain a representative of the destination.
\end{lemma}
\begin{proof}
Choose the destination trees with all lengths $L$. Unchanged
trees can simply be shortened. In the following applications of
Lemma~\ref{fen:rebuild}, the other entries at a vertex count as fixed
neighbors. We specify the order of the core union explicitly.

\paragraph{I.}
Let the operands be $a,b$. If an entry contains both, prepare its
destination tree before the union. Take as $Q$ the outside vertices
of that tree. Its first vertex on the chain of the new terminal
is made adjacent to \emph{both} $a$ and $b$. It has degree at most
three since its degree including its ordinary terminal contact
would be two. Each old terminal still requests exactly one
contact. Prepare each affected entry this way, using a single
attachment when only one operand is present. Entries touching
neither need no preparation. Now join $a,b$. The outside neighbors
of the union are exactly one per incident destination entry, since
the two contacts of each shared entry already coincide. Before
the core union each affected terminal $x$ has allowance
$f_x=\rd_K(x)+c(x)-1$ for its fixed neighbors when rebuilding
one entry, and the requested multiplicity is one. Thus \eqref{fen:eq1} at
the source suffices during all preparations. The destination
budget \eqref{fen:eq1} applies immediately after the union, also for other core
vertices whose black edges may turn red. This realizes I.

\paragraph{II.}
First join the two trees into one tree with their formal terminal
lists concatenated. For this, produce a long pendant path by a
fold in the interior of a long chain of the first tree, and identify
its free tip with a degree-two point in a long chain of the second.
The tip union costs at most three. Choose both points far from
the ends so all remaining chains are as long as needed. If either
original tree had just one terminal, remove its old free end by
absorbing leaves until only the minimal subtree connecting the
formal terminals remains. The construction retains arbitrarily
large lengths, since entire chains are removed or concatenated.
Explicitly, let $\lambda$ be \eqref{fen:eq4} for the desired rebuilding with
both formal terminal lists. Length $4\lambda$ suffices in both
source trees. Start the fold at distance $\lambda$ from a chain
end, use $2\lambda$ edges for the fold, and attach its free tip
at distance $\lambda$ from a chain end in the second tree.
Each new segment has length at least $\lambda$ before pruning.

For an element in the intersection there are now two formal
terminals at one vertex. Use the repeated-label case of
Lemma~\ref{fen:rebuild} to make the destination tree. Both formal
terminals request the same first vertex on the corresponding
destination chain. This vertex has degree at most three even counting
the two formal contacts separately. The available budget at the
actual core vertex covers both. In detail, for $a\in S\cup T$
write $j_a=\mathbf 1_{a\in S}+\mathbf 1_{a\in T}$. Then
$f_a=\rd_K(a)+c(a)-j_a$ and $m_a=j_a$, so the bound is exactly
\eqref{fen:eq1} at the source. It ends with just one contact to the new
component. This realizes II even when both entries are the same
singleton. In that case the tree before rebuilding has two formal
leaves with the same label.

\paragraph{III.}
Use the notation of \eqref{fen:eq2}--\eqref{fen:eq3}. Plan the precise trigraph
\emph{just before} joining $u$ to the intended outside vertex $v$.
Start $Q$ with $v$ and the disjoint outside portions of the $r$
destination trees, one for each $B_i\cup\{u\}$. In tree $i$ let
$w_i$ be the first outside vertex at its $u$ end. Add the edges
$vw_i$ for all $i$. This makes $Q$ connected even if $r=0$.
Specify the following contacts with the old core.
\begin{itemize}
\item The contacts at $v$ are exactly $A$.
\item Tree $i$ keeps the contacts of all vertices in $B_i$.
In particular $w_i$ sees $u$ already if and only if $u\in B_i$.
There are no further contacts.
\end{itemize}
The set of old terminals is exactly $S$ by \eqref{fen:eq2}. The degree of $v$
is $|A|+r\le d$. Each $w_i$ has at most three neighbors including
$v$ and any contact with $u$. All other outside degrees are at
most three. At $a\in S$ we have
\[
 f_a=\rd_K(a)+c(a)-1,\qquad
 m_a=\mathbf 1_{a\in A}+\#\{i:a\in B_i\}.
\]
Thus \eqref{fen:eq3} is exactly the required bound. The rebuilding lemma therefore
applies, even if $u\notin S$ or $u$ initially has a black neighbor.
In the latter case $u\notin S$ and is untouched during rebuilding.

Now contract $v$ into $u$. This changes the core exactly as specified
in III. If $u\in B_i$, its contact with $w_i$ coincides with the
one it receives from $v$. Otherwise $w_i$ becomes its new contact
for that tree. The outside degree contribution at the core is
therefore exactly the one in \eqref{fen:eq1} for the destination, without a
temporary extra edge. This also handles $B_i=\varnothing$, when
the new tree is a pendant path at $u$. If $u$ has black neighbors, each one that
gains a red edge is a core vertex and was included in the test
of the destination state. No outside vertex gains red degree.
The case $r=0$ simply deletes this entry by absorbing $v$.

All cases use only prescribed finite targets. The necessary lower
bounds on the source lengths can be combined by taking a maximum.
\end{proof}

\begin{corollary}\label{fen:some}
For a fixed core and list of attachment pairs the following are
equivalent for $d\ge4$.
\begin{enumerate}
\item Some assignment of positive path sizes admits a $d$-sequence.
\item The initial state reaches the goal.
\item Every assignment with all path sizes sufficiently large
admits a $d$-sequence.
\end{enumerate}
The common sufficient size in the last assertion is computable
when the initial state reaches the goal.
\end{corollary}
\begin{proof}
Necessity is Lemma~\ref{fen:necessary}. Given a finite path of states to
the goal, apply Lemma~\ref{fen:transition} backwards to obtain sufficient
lengths at the start. Every initial tree has just two terminal
leaves, so it is precisely a subdivided path between the given
attachments. Recall that a path of size $s$ has $s+1$ edges
including its two attachment edges. The remaining implication
is immediate.
\end{proof}

\subsection{Prescribed lengths and running time}\label{fen:sec:actual}

For $d\ge4$ the following algorithm avoids any need to optimize the
bounds in the rebuilding lemma. Keep the actual trigraph throughout.

\begin{enumerate}
\item If no paths remain outside the core, solve by exhaustive
search. Otherwise build the finite system of Subsection~\ref{fen:sec:system}
and test reachability. If the goal is unreachable, reject.
\item If reachable, try uniform path sizes $s=1,2,\ldots$ on the
current core and current attachment pairs, using exhaustive search
for a $d$-sequence. Stop at the first successful $s$, saving the
sequence. This loop terminates by Corollary~\ref{fen:some}.
\item If all actual remaining sizes are at least $s$, shorten all
of them to $s$ and use the saved sequence. Otherwise incorporate
one path of size less than $s$ into the core at its actual size,
and repeat from step 1.
\end{enumerate}

Moving a path into the core changes only the description. It
preserves the hypotheses on all remaining paths. The number of
iterations is at most the initial $p+1$. For any bounds on $h,p,d$
there are finitely many possible cores and attachment lists. For
each, finite reachability first excludes the unsuccessful cases,
and then the search for $s$ terminates on all remaining cases.
Consequently a common upper bound on the time and successful size
$s$ is computable from those three bounds. Enlarging $h$ by this
bound and reducing $p$ by one gives a computable recurrence.
Initially $h,p,d$ are bounded in terms of $k$ alone. The tests on
actual path sizes and the final shortening take polynomial input
time. This proves the claimed fixed-parameter running time for
these thresholds.

Combining this with Subsection~\ref{fen:sec:three}, the low-width algorithm
and the preprocessing from \cite{stacs} proves Theorem~\ref{fen:main}.
Only the first successful threshold needs to return its sequence.
The preprocessing then lifts that sequence to the original graph.

\begin{corollary}[Exact path shortening]\label{fen:cap}
There is a computable $C(h,p)$ such that in the preprocessed
trigraph one may simultaneously replace every path of size
$s_i$ by a path of size $\min(s_i,C(h,p))$ without changing
the optimum. An optimal sequence on the shortened trigraph lifts
by consecutive path contractions.
\end{corollary}
\begin{proof}
Assume $p>0$, so a fully red outside vertex has degree two and both
optima are at least two. Shortening to positive sizes cannot lower
the optimum, since the original instance can perform the shortening
first. Indeed the only red degrees off the core are two and those
on the core are unchanged. It suffices to preserve every positive
decision for $2\le d\le D_0$.

For $d=2,3$ use the saturation of Subsection~\ref{fen:sec:three} at
threshold $d$. Take a cap larger than the maximum order of its
final generators. A positive input expands some generator.
Shortening only the designated paths preserves the marked skeleton,
including the distinction between direct edges and chains with
interior vertices. Every chain shortened this way still has more
vertices than the entire generator, since it contains a capped
path. Hence the same generator still lies below the result. For
a graph consisting of one red cycle, use the same length argument.

For each $d\ge4$ up to $D_0$, take a cap at least as large as all
successful uniform sizes in the bounded recursion just described,
including the enlarged cores. Fix the rule for choosing a short
path, for example the first in the original order. Capping the
input lengths cannot change any test of being strictly shorter
than a successful uniform size, and every path incorporated into
the core retains its exact size. Thus the algorithm makes the
same decisions on both inputs. Taking a common maximum proves
the claim.
\end{proof}

\paragraph{What the proof gives.}
The proof gives a computable dependence on the parameter. We do
not obtain an elementary bound. In particular the
search for a common path size would be unjustified without the
independent finite reachability test. Conversely, reachability
alone need not certify the actual input when some paths are short.
The proof uses the core and path decomposition of \cite{stacs}
and replaces the approximate simulation by the two arguments above.

\FloatBarrier
\Needspace{12\baselineskip}
\section{Approximating twin-width parameterized by bandwidth}\label{sec:approx}

\begin{theorem}\label{approx:main}
Given a graph $G$, one can compute a contraction sequence of width at most
$3\tww(G)+3$ in time $f(\bw(G))\,n^{O(1)}$.
Given an ordered partition into blocks of size at most $b$ with every
edge inside one block or between consecutive blocks, the time bound is
$2^{O(b\log(b+1))}n$ on a word RAM with adjacency lists.
\end{theorem}
The output guarantee is independent of the bandwidth. The proof uses
a projection onto blocks, followed by exact optimization over interleavings
of local histories. The only external ingredient for the graph-only input
is the bandwidth approximation of Chudnovsky, Lokshtanov and Nevo
\cite{cln}.

\subsection{Projecting an optimal sequence}
Let $B_1,\ldots,B_m$ be the given nonempty blocks. The empty graph is
trivial. A block phase is a sequence starting from singletons, performing
only merges within blocks and ending with one part per block. Write
$D$ for the least width of such a phase. The support graph of the final
partition is a subgraph of a path. Merging the first two parts repeatedly
in block order finishes with width at most $\max(D,2)$.

\begin{lemma}\label{approx:projection}
If $d=\tww(G)$, then $D\le 3d+3$.
\end{lemma}
\begin{proof}
Fix a width-$d$ sequence. Project each of its partitions onto the blocks,
replacing every part $X$ by the nonempty fragments $X_i=X\cap B_i$.
Only fragments in blocks $i-1,i,i+1$ can be red neighbors of $X_i$.
Fragments of a different part $Y$ can be red to $X_i$ only when $X,Y$
were red in the original partition. Hence the projected red degree is
at most $3d+2$, counting at most two other fragments of $X$.

An original merge of $A,B$ into $C$ may require many binary merges.
Merge $A_i,B_i$ where both exist, in increasing order of $i$.
The following check handles intermediate partitions. In each block
the region of $C$ is represented by either one merged fragment or up to
two old fragments. A lone fragment can be regarded as either old or
merged. Use the merged interpretation on the processed prefix of blocks
and the old interpretation on the suffix.

\paragraph{Outside the region.}
Consider $X_i$ with $X$ different from $A,B$.
If $X$ is red to at least one of $A,B$ before the merge, put $r$
equal to the number of these red pairs. In each of the three relevant
blocks the region contributes at most $r$ red neighbors, since even
a processed block contributes at most one. All other original red
neighbors contribute at most $3(d-r)$ in total, and the same part $X$
contributes at most two. If $r=0$, use the post-merge partition instead.
An unprocessed block contributes zero from the region and a processed
block contributes at most one, possible only when $X,C$ are red.
The bound in either case is $3d+2$.

\paragraph{Inside the region.}
For a processed $C_i$, use its at most $d$ original red neighbors
after the merge to bound the external contribution by $3d$.
Within the region it sees at most one fragment to its left and at most
two to its right. This is the reason for using increasing block order.
For an unprocessed $A_i$, use the pre-merge partition. If $A,B$ are red,
there are at most $3(d-1)$ external contributions and at most five
other fragments in the region. Otherwise there are at most $3d$
external contributions. Each adjacent block can contribute at most
one red neighbor from the region, because an old $B_j$ is homogeneous
to $A_i$, and a processed block has only one fragment. In the same
block $B_i$ is homogeneous to $A_i$. The case of $B_i$ is symmetric.
This proves the bound at every binary step. Projection of the last
partition gives exactly the desired blocks.
\end{proof}

\subsection{Computing the optimum block phase}
A local history for $B_i$ is an ordered list of binary merges from its
singletons to one part. A merge can be named by the two subsets it
joins, together with the block index. Histories have no repeated moves.
There are
\[
  \prod_{j=2}^{s}\binom{j}{2}=\frac{s!(s-1)!}{2^{s-1}}
\]
histories on $s\ge 1$ vertices. Add empty sentinel blocks $B_0,B_{m+1}$
with empty histories.

For $1\le i\le m$, a triple history $H_i$ interleaves one local
history from each of $B_{i-1},B_i,B_{i+1}$. Its cost $c_i(H_i)$ is
the largest red degree of a part of $B_i$ in any prefix, including
the empty prefix, computed on these three blocks alone. This is exact
for those parts, since there are no edges to more distant blocks.
Other blocks may perform arbitrarily many moves between two consecutive
moves of $H_i$ without affecting this degree.
Figure~\ref{fig:glue} illustrates how the histories fit together.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.38cm,y=.75cm,>=Stealth,font=\small]
\foreach \y/\text in {2/{H_i},1/{H_{i+1}},0/{H}}{
  \node[anchor=east,navy] at (-.52,\y) {$\text$};
  \draw[->,navy!50] (-.4,\y)--(7.7,\y);}
\foreach \x/\lab in {1/b_1,3/c_1,4/b_2,6/c_2}{
  \draw[teal,densely dashed] (\x,0)--(\x,2);
  \foreach \y in {0,1,2}{
    \node[draw=teal,fill=teal!6,rounded corners=2pt,minimum width=8mm,
      minimum height=5mm] at (\x,\y) {$\lab$};}}
\foreach \y in {0,2}{
  \foreach \x/\lab in {0/a_1,5/a_2}
    \node[draw=navy,fill=white,rounded corners=2pt,minimum width=8mm,
      minimum height=5mm] at (\x,\y) {$\lab$};}
\foreach \y in {0,1}{
  \foreach \x/\lab in {2/d_1,7/d_2}
    \node[draw=rust,fill=white,rounded corners=2pt,minimum width=8mm,
      minimum height=5mm] at (\x,\y) {$\lab$};}
\end{tikzpicture}
\caption{A common order $H$ for two consecutive histories. Letters
$a,b,c,d$ denote moves in $B_{i-1},B_i,B_{i+1},B_{i+2}$, respectively.
The two histories agree on the four moves in the shaded boxes.
Inserting the $d$-moves in the indicated gaps preserves both orders.}
\label{fig:glue}
\end{figure}

\begin{lemma}\label{approx:glue}
Triple histories are restrictions of a common block phase if and only
if each consecutive pair agrees on its ordered subsequence in the two
shared blocks.
\end{lemma}
\begin{proof}
Necessity is immediate. Suppose that a total order has already been
constructed for blocks up to $B_i$ using the previous histories.
Its overlap with $H_i$ consists of $B_{i-1},B_i$ with the same ordered
moves. Insert the new moves of $B_{i+1}$ into the gaps between those
shared moves, including both end gaps, in the order specified by
$H_i$. This preserves every earlier restriction. Empty overlaps and
blocks with no moves pose no problem. Induction constructs the order.
\end{proof}

For a triple history $H_i$ write $L(H_i)$ and $R(H_i)$ for its
restrictions to the left pair and right pair, respectively. Initialize
$F_0$ to zero on all histories for $(B_0,B_1)$. For every triple history
at position $i$, perform the relaxation
\[
 F_i(R(H_i)) \gets
 \min\bigl\{ F_i(R(H_i)),\ \max\{F_{i-1}(L(H_i)),c_i(H_i)\}\bigr\},
\]
starting with entries at infinity. By Lemma~\ref{approx:glue} and the local
cost calculation, $\min F_m=D$. Store attaining transitions and use
the insertion procedure to recover a sequence. When $m=1$ the same
recurrence just computes the exact twin-width.

There are at most $(b!)^6 3^{3b}$ triple histories per position.
Even exhaustive table lookup and direct red-degree evaluation on each
prefix fit in $2^{O(b\log(b+1))}$ time per position. Local induced
graphs can be built from adjacency lists, since maximum degree is
less than $3b$. During reconstruction, keep a linked list of global
moves and pointers to the moves in the two overlapping blocks.
Append moves after the last common move at the end of the list and
insert the other new moves just before their next common move.
This costs $O(b)$ per position. Merge identifiers for the final sequence
can then be assigned by a single scan.

\subsection{Graph-only input and approximation ratio}
Run the algorithm of Chudnovsky, Lokshtanov and Nevo~\cite[Theorem~1.1]{cln} for successive integer thresholds
$r=1,2,\ldots$ until it returns a layout. Its other possible output
is a subtree of bandwidth at least $r$, so the process stops by
$r=\bw(G)+1$. Compress gaps in the layout. The returned bandwidth is
bounded by a computable function of $\bw(G)$. Partition the order into
consecutive blocks of the returned bandwidth (use size one if it is
zero), with a possibly shorter last block. No edge skips a block.
Combining the dynamic program with Lemma~\ref{approx:projection} proves
Theorem~\ref{approx:main}.

\begin{corollary}
Computing twin-width admits an FPT $9/2$-approximation parameterized
by bandwidth, with a witnessing sequence.
\end{corollary}
\begin{proof}
First test for width zero by repeatedly contracting twins, that is,
vertices with equal neighborhoods outside their pair. A complete
sequence at width zero must begin with such a pair if there are at
least two vertices. Such a
contraction gives an induced subgraph and is reversible at width zero.
Then use the constructive width-one algorithm of \cite{ahn}. If both
tests fail, $d\ge 2$, so $3d+3\le (9/2)d$.
\end{proof}

\paragraph{Approximating the value.}
For a numerical estimate there is a further consequence of
Theorem~\ref{two:main}. Since $\tw(G)\le\bw(G)$, one can also test
$d=2$ in FPT time after excluding $d\le 1$. Return the exact value in
these small cases and otherwise return the width of the sequence
computed above. This is a $4$-approximation of the value, since
$3d+3\le 4d$ for $d\ge 3$.

\subsection{A limitation for exact recognition}
Take vertices $0,\ldots,6$ in this order and edges
\[
 03,\ 04,\ 12,\ 14,\ 15,\ 26,\ 35,\ 36,\ 45,\ 56,
\]
where $ij$ denotes $\{i,j\}$. This layout has bandwidth four.
Split after vertex $3$. The number of distinguishing vertices of
$i,j$ is $|(N(i)\mathbin\triangle N(j))\setminus\{i,j\}|$.
For pairs $01,02,03,12,13,23$ in the first block the counts are
$3,4,3,3,4,3$. For $45,46,56$ in the second block they are $3,4,3$.
Thus every first merge in a block phase costs at least three.
Yet there is a width-two sequence, beginning with
\[
 \{0,5\},\quad\{3,6\},\quad\{0,4,5\},\quad\{0,3,4,5,6\},
\]
where each displayed set is the new part. Then absorb $1$ and $2$.
All pairs have at least two distinguishing vertices initially.
Hence $\tww(G)=2$. The example rules out exactness of this particular
block restriction. Section~\ref{sec:band} shows that exact optimization
at bounded bandwidth is NP-hard even with a supplied layout.

\FloatBarrier
\Needspace{12\baselineskip}
\section{NP-hardness at constant bandwidth}\label{sec:band}

\begin{theorem}\label{band:main}
It is NP-complete to decide whether $\tww(G)\le \wval$ on graphs supplied
with a layout of bandwidth at most $10^9$.
The reduction has optimum $\wval$ for satisfiable instances and
$16\,384$ for unsatisfiable ones. It also supplies a sequence
of width at most $16\,384$ without knowing the answer.
Consequently computing twin-width parameterized by bandwidth is
para-NP-hard and admits no XP algorithm unless $\mathrm P=\mathrm{NP}$.
\end{theorem}

We reduce from 3-SAT~\cite{gj}. The reductions
of~\cite{bbd,lax} motivate the use of forced contractions. Bounded
bandwidth also bounds the maximum degree, so we distribute the tests
over layers and give each layer its own auxiliary vertices. All
vertices and edges below belong to the ordinary input graph.

\paragraph{Proof outline.}
A Boolean choice uses three vertices. A merge of the center with one leaf
selects a truth value and reduces the number of parts seen by each
satisfied literal by one. A test merges vertices in two different tracks.
Their new part sees both sets of literal vertices. Without any satisfied
literal the red degree is one too large. A regular sparse pattern of
edges between layers forces these tests to start in order. The
auxiliary vertices, called guards, supply fixed contributions to the red
degree. The first possible contraction of guards requires a particular
last-layer pair to have merged. Subsections~\ref{band:sound} and~\ref{band:complete}
verify the two implications separately.

\begin{center}
\begin{tabular}{lll}
\toprule
Parameter & Value & Role\\
\midrule
$r$ & $2^{12}=4096$ & Pairs of guards per group\\
$d$ & $4r-1=\wval$ & Width threshold\\
$p$ & $17$ & Neighbors on one track in an adjacent layer\\
$h$ & $p^2=289$ & Positions on each track in a layer\\
\bottomrule
\end{tabular}
\end{center}

\subsection{A grid of clauses}\label{band:grid}
Start with a 3-CNF on $n\ge 4$ variables and $m\ge 1$ clauses. Discard
tautologies and repeated literals, adding dummy variables or handling
trivial inputs separately. In cell $(a,b)$ of an $m$-by-$n$ grid introduce
two variables $x_{ab},y_{ab}$. Force $x_{ab}=x_{a+1,b}$ by the usual
two binary clauses when $a<m$. In every cell impose
\[
  \neg y_{ab}\ \vee\ y_{a,b-1}\ \vee\ \ell_{ab}.
\]
Omit the middle term for $b=1$. The last term is the literal of variable
$b$ in original clause $a$, written using $x_{ab}$, and is omitted if
absent. Require $y_{an}$ by a unit clause at the last cell of each row.
There are at most four clauses per cell. Each clause contains one to
three distinct variables, and each variable occurs at most five times.
An assignment satisfying the original instance extends by taking prefix
disjunctions for $y$. Conversely, if no literal in a row is true, the
row forces all its $y$ variables false. This proves equivalence.

Give each cell four consecutive layer indices in row-major order, one
per clause, leaving unused indices blank. Set
\[
 M=4n,\qquad N=M+4mn,\qquad L=N+M .
\]
The grid occupies indices $M+1,\ldots,N$. The first and last $M$
layers are blank. The home index of a grid variable is the first of
its cell's four indices. In a clause at index $i$, assign a literal
to side $\cB$ if it belongs to the next row, and to $\cA$ otherwise.
The home index $j$ of this literal's variable satisfies
\[
 \cA:\quad i-7\le j\le i,\qquad
 \cB:\quad i+M-3\le j\le i+M .
\]

Figure~\ref{fig:tracks} shows why a displacement of $M$ between
tracks allows both kinds of incidences to be realized by short edges.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.83cm,y=0.75cm,>=Latex,font=\small]
\draw[thick,navy] (0,2)--(15,2);
\draw[thick,teal] (0,0)--(15,0);
\foreach \x in {0,1,2,3,4,5,6,7,8,9,10,11,12,13,14,15}{
\fill[navy] (\x,2) circle (1.7pt);
\fill[teal] (\x,0) circle (1.7pt);}
\foreach \x in {1,2,3,4,5,6,7,8,9,10}
{\draw[gray!65,dashed] (\x,2)--(\x+4,0);}
\draw[rust,line width=1.6pt,dashed] (5,2)--(9,0);
\node[above,navy] at (5,2){$\cA_i$};
\node[below,teal] at (9,0){$\cB_i$};
\node[above,navy] at (9,2){$\cA_{i+M}$};
\node[above,navy] at (1,2){track $\cA$};
\node[below,teal] at (1,0){track $\cB$};
\draw[teal,thick,->] (9,.08)--(9,.70);
\node[draw=teal,fill=white,rounded corners=2pt,anchor=west,inner sep=3pt] at (8.5,1.05)
{variable of next row};
\draw[navy,thick,->] (5,1.92)--(5,1.4);
\node[draw=navy,fill=white,rounded corners=2pt,anchor=east,inner sep=3pt] at (5.5,1.05)
{local variable};
\end{tikzpicture}
\caption{The middle of the layout, schematically. Dashed lines indicate
intended contractions. They are absent from the edge set. Both test
vertices have short edges to their respective literal vertices.}\label{fig:tracks}
\end{figure}

\subsection{Signals, truth values and prescribed guard neighbors}\label{band:signal}
We use two tracks $\cA,\cB$. Their signal vertices in layer $i$ are
$A_{i,u},B_{i,u}$ for $u\in\F_p^2$. The two vertices at $(i,u)$ form
an \emph{intended pair}. Between successive layers on each track put
the edges
\[
 (i,u)\sim(i+1,u+s),\qquad
 s\in S=\{(a,a^2):a\in\F_p\}.
\]
There are no other edges between signal vertices. In particular there
are no edges between tracks. The pair at $(L,(0,0))$ is the
\emph{terminal pair}.

\begin{lemma}\label{band:overlap}
Identify the two track names when counting common neighbor positions.
Two different positions $(i,u),(j,v)$ have at most two common neighbor
positions.
\end{lemma}
\begin{proof}
If $i=j$, two distinct translates of $S$ meet in at most one point,
since subtracting their parabola equations gives a nonconstant linear
equation or an impossibility. The same holds for $-S$. If $|i-j|=2$,
a translate of $S$ meets a translate of $-S$ in at most two points
by a quadratic equation with nonzero leading coefficient. Other
distinct layers have no common neighbor layer.
\end{proof}

For each grid variable $z$ make a triple $c_z,t_z,f_z$ with no internal
edges. A positive occurrence of $z$ designates $c_z,t_z$ and a negative
one designates $c_z,f_z$. Join both designated vertices to every
signal vertex in its clause layer on the assigned side only.
Thus each signal has at most six such neighbors. Each triple has
neighbors in at most five sets of $h$ signals.

\paragraph{Padding.}
A pad means a specified set of guard vertices adjacent to the indicated
vertices. All pads are mutually disjoint. The construction of their
vertices, and extra edges for the terminal pair, follow in
Subsection~\ref{band:guard}.
For each triple use a common pad of size $5r$ adjacent to all three,
and two separate pads of size $5r/2$ each adjacent only to $t_z$ or
only to $f_z$, respectively.

For an intended pair at $(i,u)$ put
\[
 a_i=p\,\mathbf 1_{i>1},\qquad b_i=p\,\mathbf 1_{i<L},\qquad
 e_{iu}=4\,\mathbf 1_{(i,u)=(L,(0,0))}.
\]
Let $\lambda_i=0$ on blank layers and $\lambda_i=2s_i-1$ for a
clause of length $s_i$. Give its two signals private pads whose
sizes differ by at most one and sum to
\begin{equation}\label{band:pads}
 P_{iu}=d-a_i-2b_i-\lambda_i-e_{iu}.
\end{equation}
Additionally, each first-layer intended pair gets a shared pad of
$2p$ vertices adjacent to both members. Each private pad has size
between $8163$ and $8192$. A shared pad distinguishes members of
different first-layer pairs while contributing zero red neighbors
to its own intended merge.

\subsection{Keeping the guard vertices fixed}\label{band:guard}
The guards form a cyclic sequence of groups, of length at least 12.
Each group has $r$ slots indexed by $x\in\F_2^{12}$, each consisting
of two vertices indexed by bits 0 and 1. There is no edge inside a slot.
For the following rules compute in $\F_2$ and set
\[
 Q(x)=\sum_{j=1}^6 x_{2j-1}x_{2j},\qquad
 H(x,y)=Q(x)+Q(y)+x\cdot y .
\]
\begin{enumerate}
\item In the same group, join distinct slots $x,y$ completely if
$H(x,y)=1$ and leave them anticomplete otherwise.
\item Between consecutive groups in forward cyclic order, put a
perfect matching between each pair of slots $x,y$. Bits $a,b$ are
matched exactly when $a+b=H(x,y)$.
\item From a group to the group two steps forward, join slots $x,y$
completely if $H(x,y)+x_1=1$, and leave them anticomplete otherwise.
\end{enumerate}
There are no further guard-to-guard edges. One exception is specified
below. The linear term in the third rule distinguishes two otherwise
similar neighborhoods at distance two.

\paragraph{Placement.}
Organize the groups in nonempty runs in cyclic order
\[
 \cA_1,\ldots,\cA_L,\cB_L,\ldots,\cB_1 .
\]
Each private signal pad belongs to the run of its signal. First-layer
shared pads use $\cA_1$. Triple pads use $\cA_j$ at their home index.
For each pad allocate fresh consecutive groups, using at most $r/8=512$
vertices of each, taking slots in sibling order.
More explicitly, list the pairs of slots $x,x+e_1$ with $x_1=0$
in any order, where $e_1$ is the first coordinate vector. List
the two vertices of each slot consecutively. A pad takes a prefix
of this list, filling each allocated group up to the limit except
possibly the last. Every group is
allocated to at most one pad. Thus at most three non-guard vertices meet
any pad group. The number of groups per run, including an extra empty
group at each end, is less than $6000$.
There are at most $16h$ for private pads, $h$ for shared pads,
$2(40+20+20)$ for triples, and two empty groups. Here an empty
group is one that carries no pad.

\paragraph{The release.}
Choose the two consecutive empty groups at the junction $\cA_L,\cB_L$.
Delete the matching between their slots of index zero. Call these two
slots the seed slots. From each seed slot put a perfect matching to
the terminal pair, joining like bits with $A$ labeled 0 and $B$ labeled 1.
Thus each terminal signal sees two seed vertices and their union sees
four. Figure~\ref{fig:release} shows the change at the junction.
No other guard edges are added. This completes the definition
of the graph. Every pair of vertices for which no edge was specified
is nonadjacent.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.15cm,y=0.75cm,>=Latex,font=\small]
\foreach \xx/\lab in {0/{\text{slot }x},3/{\text{slot }y},6/{\text{seed}},9/{\text{terminal}},12/{\text{seed}}}{
 \draw[rounded corners=4pt,gray!60] (\xx-.28,-.35) rectangle (\xx+.28,1.35);
 \foreach \yy in {0,1}{\fill[navy] (\xx,\yy) circle (2.6pt);}
 \node[above] at (\xx,1.45){$\lab$};}
\draw[teal,thick] (0,0)--(3,1) (0,1)--(3,0);
\foreach \y in {0,1}{
 \draw[rust,thick] (6,\y)--(9,\y)--(12,\y);}
\node[below] at (1.5,-.4){ordinary matching};
\node[below] at (9,-.4){replacement at the junction};
\end{tikzpicture}
\caption{Each slot has $2r$ matching partners, including the terminal
pair for a seed. Before its partners merge, a slot merge costs at
least $4r=d+1$.}\label{fig:release}
\end{figure}

\begin{lemma}\label{band:guarddist}
Each guard has at least $5r-3\sqrt r-4$ guard neighbors. Two guards
in different slots have more than $d$ distinguishing guard vertices
outside their own slots.
\end{lemma}
\begin{proof}
For each fixed $x$, a row of $H$, also with any added linear function
of the column or constant, has weight $(r\pm\sqrt r)/2$.
Indeed the signed sum factors into six sums of the form
$\sum_{a,b=0}^1(-1)^{ab+\alpha a+\beta b}=\pm2$.
The same is true of columns. Each of the two neighboring groups
contributes $r$ neighbors before the deletion, and each of the three
other groups in range contributes at least $r-\sqrt r$ up to the
omitted own slot. This gives the degree bound.

We count differences before the exceptional deletion. For counting
purposes extend the same-group rule also to equal indices, then discard
both slots being compared. Omitting these slots and the exceptional
deletion can together cost at most eight vertices in the following
estimates. Each group seen by just one guard contributes at least
$r-\sqrt r$ before these losses.
\begin{enumerate}
\item In the same group, different indices give row differences that
are nonconstant affine functions. In each of the five groups in range
this gives $r$ differences, since differing matchings give two
differences per slot, as do opposite complete and empty blocks.
\item For consecutive groups the four groups in the overlap each have
one matching versus one complete-or-empty pattern, giving $r$ differences
each. Two further groups are seen by just one guard.
\item At distance two, four groups are seen by just one guard.
For different indices the intervening group supplies $r$ differences
from the two matching patterns. For equal indices $x$, in the earlier
group compare $H(x,y)$ with $H(y,x)+y_1$. Exactly half the slots differ.
\item At distance at least three, at least six groups are seen by just
one guard.
\end{enumerate}
Even $5r-6\sqrt r-8>d$ with the chosen constants.
\end{proof}

\begin{lemma}\label{band:freeze}
In a sequence of width at most $d$, the first merge involving any
guard must be within a seed slot and requires the terminal signals
to be in the same part already.
\end{lemma}
\begin{proof}
All guards are singletons until then. Lemma~\ref{band:guarddist} excludes
a merge of different slots. For a guard merging with a part of ordinary
vertices, select one vertex of that part. It sees at most $r/8$ guards
in any group, including seed groups. At least
$5r-3\sqrt r-4-5r/8>d$ guard neighbors distinguish it from the guard.
A nonseed slot has two vertices differing on all $4r$ vertices of
the two neighboring groups. For a seed slot the count is $4r-2$,
plus the two distinct parts of the terminal signals if still separate.
Each such part is a red neighbor of the proposed union.
\end{proof}

\subsection{The bandwidth bound}\label{band:layout}
Assign the signals and guard run on each side of layer $i$ to a physical
position according to the maps
\[
  \pi_{\cA}(i)=i+\max(0,i-N),\qquad
  \pi_{\cB}(i)=i+\min(M,i-1).
\]
Put each variable triple at the $\cA$ position of its home index.
Both tracks start together and finish together, and each advances
one or two positions per step. In the grid region the $\cB$ track is
exactly $M$ positions ahead. Consequently each clause edge has
physical length at most seven. Track edges have length at most two,
and guard edges at most four, since the runs follow the two tracks
in opposite directions and turn at the common ends. All other edges
are within positions, including edges involving the shared pads
and the terminal pair.

Each position contains at most one run of each side, hence fewer than
$2(6000\cdot 2r+h)+6<10^8$ vertices. Within each position choose any
order and concatenate in increasing position. The resulting bandwidth
is less than $8\cdot10^8$. The construction uses a constant number
of vertices and edges per layer, so writing the graph and its layout
takes polynomial time. The constant in this assertion is very large.

\subsection{Soundness}\label{band:sound}
Fix a sequence of width at most $d$ and consider the prefix strictly
before its first guard merge. We call $c_z,t_z$ a true choice and
$c_z,f_z$ a false choice. We prove that the corresponding values persist throughout
this prefix after they are chosen.

\begin{lemma}\label{band:shape}
The only merges in the prefix are choices and intended signal pairs.
\end{lemma}
\begin{proof}
Consider a first violation. A part containing a vertex from one triple
and any vertex outside that triple would see its $5r$ common pad in
red. A union containing both leaves of a triple would see their
two private pads in red, also totaling $5r$. A union of at least
three signals sees at least $3\cdot8163>d$ private pad vertices in red.

It remains to exclude two singleton signals that are not mates.
For a signal $v$ at layer $i$, let $q_v$ count its private pad and
its shared pad if present. Directly from~\eqref{band:pads},
\[
 q_v+a_i+b_i\ge8197 .
\]
Indeed an interior signal has at least $8163+34$, a last-layer signal
has at least $8181+17$, and a first-layer signal has at least
$8174+34+17$. The two signals have disjoint pads. All signal parts
so far correspond to single positions, by minimality of the violation.
Each signal has one neighbor at each of its $a_i+b_i$ neighboring
positions. Delete from both lists every common position, at a total
loss of at most four by Lemma~\ref{band:overlap}. Also delete possible
occurrences of the merging signals themselves, at a loss of at most
two. Each remaining entry gives a different external part that
distinguishes the two signals. Including pads, the cost is at least
$2\cdot8197-6>d$.
\end{proof}

\begin{lemma}\label{band:order}
Layers start in increasing order of index. At the first signal
merge of any nonblank layer, its clause has a satisfied literal.
\end{lemma}
\begin{proof}
For an intended merge at $(i,u)$ let $v_-$ and $v_+$ be the numbers
of already merged neighbor positions in the preceding and following
layers respectively. For a clause let $s_i$ be its size and $k_i$
the number of literals already made true by choices. Put both numbers
equal to zero on blank layers. The red degree of the new part is exactly
\begin{equation}\label{band:cost}
 P_{iu}+e_{iu}+2a_i-v_-+2b_i-v_++2s_i-k_i .
\end{equation}
The private pads and the exceptional seed edges contribute the first
two terms. The shared first-layer pad is complete to the pair. Each
neighbor position supplies two red neighbors if untouched and one if
merged, because its two edges to the intended pair form a matching.
Each literal contributes one part precisely when the designated
vertices were joined, and two otherwise. All these parts are distinct
across literals because the clause uses distinct variables. Each is
red to the new part, since the other signal has no edges to that triple.

By~\eqref{band:pads} and~\eqref{band:cost} legality requires
\[
  v_-+v_+\ \ge\ a_i+\mathbf 1_{s_i>0}-k_i .
\]
For $i>1$ this is positive even with three true literals. Therefore
a new layer other than the first can start only next to a started
layer. Inductively the started layers are an initial segment.
At the first merge of a clause layer, $v_+=0$ and $v_-\le a_i$,
forcing $k_i\ge1$.
\end{proof}

By Lemma~\ref{band:freeze} the terminal pair has merged in this prefix,
so every layer has started. Lemma~\ref{band:shape} ensures that values
chosen at different times are consistent. Extending the partial
assignment arbitrarily satisfies all grid clauses and hence the
original instance.

\subsection{Completeness}\label{band:complete}
Fix a satisfying assignment of the grid clauses. We give all stages
of a width-$d$ sequence. We repeatedly use the following elementary
fact. Joining two parts whose incidences to a third part include
a red pair cannot increase the number of red neighbors of that
third part contributed by the two inputs. If both incidences are
homogeneous, an increase is possible only when the two relations differ.

\subsubsection{Choices and signal pairs}
First perform the corresponding choice in every triple. Its cost
is at most $5r/2+5h<d$, from the one varying private pad and all
incident signals. Other triple parts have no edges to this triple.
Each guard is used by at most one triple, and each untouched signal
sees at most three such choices.

Now join every intended pair, in increasing layer order and arbitrary
order within a layer. In~\eqref{band:cost} we have $v_-=a_i$ and $v_+=0$.
Every clause has $k_i\ge1$. Thus every new part has red degree at most
$d$. A previously paired neighbor had red edges to both inputs, and
so its red degree only decreases. A singleton signal has at most
$2p$ neighboring signal positions and at most six literal neighbors
that can give red edges at this stage. All triple parts see at most
$5h$ signal parts and at most $5r/2$ red pad vertices. A singleton
guard has at most three non-guard neighbors. This proves the bound
for every part, including parts that are not being contracted.

\subsubsection{Joining the two guards of each slot}
First join one seed slot. Its matching partners contribute
$4r-2$ singleton guards and one terminal part, totaling $d$.
Join a nonseed slot in the other seed group, then a second nonseed
slot in that group. Both have a joined partner in the first group.
Finish the first seed group and then the second. In these two groups
there are no pads. Every slot joined after the first has a joined
matching partner, with the terminal part counting as one for a seed.
Continue around the cycle one whole group at a time, starting next
to the completed groups.

For any slot, the original $2r$ matching partners cost two each if
unjoined and one each if joined. Every further group has all $r$
slots of the preceding group joined, giving cost at most $3r$ from
matchings. At most three further red neighbors are possible from
its pad. Same-group and distance-two blocks between distinct slots
remain homogeneous. For already joined slots the matching cost can
only decrease. Any guard still singleton sees at most $2r$ joined
matching partners and at most three further parts in red.

During this and the next two stages, non-guard parts stay within the
bound for the following reasons.
For a paired signal every incident private pad vertex was already
red, and grouping such vertices cannot increase their total count.
The two seed slots also start entirely red to the terminal part.
The only possible extra cost is from the shared first-layer pad,
which is in a single group. By construction its $p$ padded slots
form a union of sibling pairs and one extra slot.
Slot joins create no red incidence there,
sibling joins create at most one, and merging the resulting parts
into a single growing part creates at most two at once. There is
slack $p$ at each first-layer signal pair because all its successor
positions have now merged.
For triple parts, the pad incident to the chosen leaf still contributes
at most $5r/2$ red neighbors. The common pad and the unchosen leaf's
pad may acquire mixed incidences during guard grouping. In each such
group the padded slots form whole sibling pairs, because these
pad sizes and the chunk size are multiples of four.
They stay homogeneous through sibling joins, and the growing merge
then adds at most one red neighbor per group. Thus $5r/2+5h+80<d$
suffices for each triple part.

\subsubsection{Reducing all guard groups}
We now have one part per slot. Within each group, pair indices
$x$ and $x+e_1$, where $e_1=(1,0,\ldots,0)$. Call them siblings.
Join each sibling pair, in arbitrary order globally. For a merged
sibling pair, either adjacent group contains at most $r$ parts.
For each of the three other groups in range we claim a bound of $r/2$.
Indeed, for the relevant complete-or-empty pattern $J(x,y)$ we have
\[
 J(x,y)+J(x+e_1,y)=y_1+\text{a constant in }\F_2.
\]
Here $J$ is $H$ with possibly a linear term on one index.
Thus for each as yet unjoined target sibling pair $y,y+e_1$, at most
one of its two slots is red to the merged source. A joined target
pair counts at most once anyway. In the source group ignore the
source itself. For a still unjoined source slot only joined target
siblings can be red in those three groups, again at most $r/2$ each.
Consequently the red degree is at most $2r+3r/2+3<d$.

Next collapse each group to one part, starting with a single part
and adding one other part at a time. Every guard part now sees at most
$5r/2$ guard parts in its own and four nearby groups, and at most
three non-guard parts. The non-guard bounds above apply throughout.

Finally contract each run to a single part, separately for every
side and index. Do so by growing a consecutive prefix of the run.
A guard part has at most four other guard parts in range, since guard
edges span at most two groups and these parts are cyclic intervals.
All its ordinary neighbors are at its own layer index, including
the neighbors from the junction and the shared initial pads. There
are at most $h+6$ ordinary parts there. A signal pair now meets
at most $32+1+2$ guard groups, counting two private pads, a possible
shared pad and the seed groups. A triple part meets at most 80 guard
groups. These support counts can only decrease in the run contractions,
and each ordinary part has at most $2p+6$ or $5h$ ordinary neighbors.

\subsubsection{Finishing the sequence}
Use layer indices rather than physical positions from here on.
Assign a variable triple its home index. At most $h+6+2=297$
parts remain per layer. Every edge between layers now has index
difference in
\[
 [-7,7]\ \cup\ [M-3,M]\ \cup\ [-M,-M+3].
\]
This follows from the literal incidences, the signal edges and
the order of the runs. In particular there are at most 23 possible
target indices for any layer, counting itself. Merge arbitrarily
within each layer down to a single part. The support bound
$23\cdot297<d$ applies throughout.

View layer $i$ as the cell with zero-based row
$\lfloor(i-1)/M\rfloor$ and column $(i-1)\bmod M$.
Adjacent cells have row difference at most two and cyclic column
distance at most seven. Scan rows in order and within each row absorb
each cell into the accumulated part of its column, starting that
part on its first occurrence. At any time each visible part meets
at most 15 columns in its neighborhood. In each such column it sees
at most one accumulated part and at most five individual unprocessed
cells. For an individual cell the latter bound follows from row
difference at most two. For an accumulated part only the current
row and the next two rows can contain such neighbors. Thus $15\cdot6$
bounds the red degree. The remaining graph on columns has support
contained in the seventh power of a cycle. Merge an increasing
prefix of consecutive columns. At most 14 outside columns touch
the prefix, and other columns have degree at most 14.
This completes the sequence.

\subsubsection{The exact two values}
There is a matching lower bound $d$ for positive instances. Any
sequence of width at most $d$ must reach the terminal pair before
a guard merge. Its first signal merge is in the first layer.
That layer is blank and has no predecessor, so~\eqref{band:cost} gives
exactly $d$ at this first merge.

For the converse bound on arbitrary instances, use any truth assignment,
for example all variables false, and run exactly the same construction
of the sequence. In a clause layer the new degree in~\eqref{band:cost}
is $d+1-k_i$. Thus the only change needed is to allow $d+1$
at an unsatisfied clause. Subsequent signal merges do not increase
that degree. The only shared pads are in the blank first layer,
which still has slack $p$ when guard grouping begins.
All other estimates continue to hold with this new bound.
This constructs a width-at-most-$(d+1)$ sequence in polynomial time.
Soundness now forces equality to $d+1$ on negative instances.
This proves Theorem~\ref{band:main}.

\subsection{Consequences for approximation and layouts}
The two sides of an intended pair need no input edge between them.
The different speeds of the tracks at the two ends of the layout
permit them to start and finish together while encoding a full
row displacement in the middle. Moreover, before release, a width-$d$
sequence must merge a pair in every clause layer, with the two
vertices $M$ physical positions apart in this layout. A bound on
the width of the layout therefore need not bound the distance between
the vertices of every necessary early merge.

The proof concerns exact computation. A failed clause can exceed
the threshold by just one. The two-value gap excludes an FPT approximation scheme
under the same complexity assumption, by taking a fixed
$0<\varepsilon<1/d$. It leaves open whether additive error one is possible.

\FloatBarrier
\Needspace{12\baselineskip}
\section{Recognizing twin-width at most five at constant pathwidth}\label{sec:five}

\begin{theorem}\label{five:main}
Deciding whether $\tww(G)\le 5$ is NP-complete even for simple
graphs given with a path decomposition of width at most $3300$
and a contraction sequence of width at most six. In the reduction,
\[
 \tww(G)=
 \begin{cases}
 5 &\text{if the formula is satisfiable},\\
 6 &\text{otherwise}.
 \end{cases}
\]
\end{theorem}

The fence and the directed propagation of constraints build on
Berg\'e, Bonnet and D\'epr\'es~\cite[Sections~4.3--4.4 of the full version]{bbd}.
We give an ordinary-graph fence for threshold five.
The bounded-pathwidth gap construction in \cite{lax} concerns a
threshold depending on the approximation factor. Here the two paths
and the contraction schedule are designed for a small fixed threshold.
The shared fences can have vertices of unbounded degree, so the proof
does not give a bandwidth bound.

\subsection{A fence on fourteen vertices}\label{five:fences}

A fence for a nonempty set $S$ uses fourteen fresh vertices numbered
$0,\ldots,13$. Each vertex of $S$ sees the first seven of them,
called the first half, and none of the second half. Each vertex
outside the fence and $S$ sees either all or none of the fence.
Within the fence, row $i$ has a one at column $j$ if bit $j$
of the following $i$-th number is set, with the low bit numbered zero.
\[
\begin{array}{rrrrrrr}
9170&13893&13730&6512&4777&11420&3851\\
9013&5325&3283&2918&13928&10526&6311
\end{array}
\]
This is a symmetric matrix with zero diagonal.

\begin{lemma}\label{five:lock}
While $S$ meets at least two parts, every fence vertex stays a
singleton and no part can meet both $S$ and its exterior.
When $S$ is a single part of red degree at most four, the fence
can be contracted into that part at width five provided its vertices
are untouched and every outside part sees the whole fence uniformly
and sees $S$ with that same color or in red.
\end{lemma}
\begin{proof}
The following are minima computed directly from the rows. Omit
the indices of the operands in each comparison.
\begin{center}
\begin{tabular}{lc}
\toprule
Comparison & Minimum Hamming distance\\
\midrule
A row against all zeros, all ones, or the first-half indicator & 6 in each case\\
Two rows in the same half & 6\\
Two rows in opposite halves & 4\\
\bottomrule
\end{tabular}
\end{center}
Before the first union touching a fence vertex, joining an element
of $S$ with an outside vertex would make at least seven fence
vertices red. A union of a fence vertex and an outside part, including
a part of $S$, is excluded by the first line applied to any vertex
of that part. Only two vertices in opposite halves could be joined.
Their union also sees every part of $S$ in red. Thus it can occur
only after $S$ is together. This last union costs at least five
even then.

For the converse, use the following order within the fence, retaining
the first name in each pair.
\[
\begin{array}{lllllll}
(0,7)&(1,2)&(8,9)&(3,4)&(10,11)&(5,6)&(12,13)\\
(1,3)&(8,10)&(1,5)&(8,12)&(0,1)&(0,8)&
\end{array}
\]
Including the single part $S$, the successive maximum red degrees
in this local calculation are
$5,5,5,5,5,5,5,5,5,4,3,2,1$. Only the part containing 0 is red
to $S$. To check the list, combine two rectangle colors by keeping
a common homogeneous color if they agree and taking red otherwise.
Outside the calculation the fence has uniform relations. Absorb the
last fence part into $S$. The stated outside condition ensures that
this preserves all external colors.
\end{proof}

We call the last operation, including the internal unions,
\emph{closing the fence}. The lower-bound argument also implies
that a graph with one of these fences cannot admit a 4-sequence.

\subsection{The logical instance}\label{five:logic}

As in Section~\ref{sec:band}, start from 3-SAT~\cite{gj}. Take a 3-CNF, discard tautologies and remove repeated literals in
each clause. We may assume at least one nonempty clause, and use
dummy variables and repeated clauses to make both the number $n$ of
variables and the number $m$ of clauses powers of two at least four.
Write $N=mn$. Index cells in row-major order by $i=an+b$,
$0\le a<m$, $0\le b<n$. Indices of cells are taken modulo $N$.
A cell contains two Boolean variables $x_i,y_i$. At that cell require
\begin{align}
 &\neg y_i\ \vee\ [y_{i-1}]\ \vee\ [\ell_i],\label{five:hor}\\
 &\neg x_i\ \vee\ x_{i+n},\label{five:vert}\\
 &y_i\quad\text{if } b=n-1.\label{five:end}
\end{align}
The second position of \eqref{five:hor} is absent in column zero.
Its third position is the literal of column $b$ in clause $a$,
using $x_i$, or absent if the variable is missing. An absent
position is always false.

The vertical implications run around a cycle in each column, forcing
a single value. The $y_i$ can be set to prefix disjunctions within
each row. Conversely, if the whole row has no true literal,
\eqref{five:hor} forces every $y_i$ in that row false, contrary to
\eqref{five:end}. This proves equivalence. With any assignment to the
original variables and the prefix disjunctions, only \eqref{five:end}
can fail.

\paragraph{Choices.}
For each Boolean variable make three vertices, a center and two
leaves for its positive and negative signs. A literal designates
the center and its own leaf. For each cell also make a \emph{selector}
$d_i$ consisting of a center and three leaves numbered $0,1,2$.
Option $j$ designates its center and leaf $j$. These sets have no
internal edges. Their vertices will be placed in protected sets
in Subsection~\ref{five:holders}.

There are five tests per cell. The first three each ask that
selector option $j$ or position $j$ of \eqref{five:hor} be realized.
The selector will be able to realize at most two options. Thus
at least one of the three positions must hold. The remaining two
tests check \eqref{five:vert} and \eqref{five:end}. A designated pair is
realized when its vertices are in the same part.

\subsection{The graph}\label{five:graph}
\subsubsection{Two paths and the tests}

A signal pair consists of two vertices on tracks $\cA,\cB$,
with no edge inside the pair. A matching between pairs joins
corresponding tracks only. Use spine pairs $s_{i,j}$,
$0\le j<10$, and test pairs $t_{i,k}$, $0\le k<5$.
Connect consecutive spine pairs in lexicographic order by matchings,
without closing the path. Connect $t_{i,k}$ to $s_{i,2k+1}$ by
a matching. Append two further pairs $P,R$ to the spine, again
with consecutive matchings.

For each of the ten spine roles $j$ place one fence around the
set of both vertices of all $s_{i,j}$. Likewise use one fence
for each of the five test roles $k$. Use a separate fence around
$P$ and another around $R$. These seventeen fences are disjoint.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1.04cm,y=.73cm,font=\small]
\foreach \i in {0,...,9}{
  \foreach \h in {0,1}{\fill[navy] (\i,\h) circle (2pt);}
  \node[navy] at (\i,.5) {$s_{\i}$};}
\draw[navy,thick](0,0)--(9,0) (0,1)--(9,1);
\foreach \k in {0,...,4}{
  \pgfmathtruncatemacro{\pos}{2*\k+1}
  \draw[teal,thick] (\pos,0)--(\pos,-1) (\pos,1)--(\pos,2.1);
  \fill[teal] (\pos,-1) circle(2pt);
  \fill[teal] (\pos,2.1) circle(2pt);
  \node[below,teal] at (\pos,-1) {$t_{\k}$};}
\node[left] at (-.8,1) {$\mathsf B$};
\node[left] at (-.8,0) {$\mathsf A$};
\draw[navy,dotted,thick] (-.7,0)--(0,0) (-.7,1)--(0,1) (9,0)--(9.7,0) (9,1)--(9.7,1);
\end{tikzpicture}

{\small One cell. Corresponding signals on opposite tracks are intended
to merge. Cell indices, fences and attachments are omitted.}
\end{minipage}\end{center}

In the following table, a literal or selector option gives edges to both
designated vertices. A \emph{pad} is a fresh vertex for this use
only, subject also to the holder construction below. Each pad is
assigned to a block so that the later contraction schedule is
unambiguous.
\begin{center}
\begin{tabular}{cll}
\toprule
$k$ & Further neighbors of $t_{i,k}^{\cA}$ & Further neighbors of $t_{i,k}^{\cB}$\\
\midrule
0 & option 0 of $d_i$ and $\neg y_i$ & none\\
1 & option 1 of $d_i$ and $y_{i-1}$, subject to omission & none\\
2 & option 2 of $d_i$ and $\ell_i$, subject to omission & none\\
3 & $\neg x_i$ & $x_{i+n}$\\
4 & two pads and $y_i$ in the last column, three pads otherwise & none\\
\bottomrule
\end{tabular}
\end{center}
The two omitted-position rules are important.
\begin{itemize}
\item In column zero replace $y_{i-1}$ by two pads assigned to
the $y_{i-1}$ block.
\item If $\ell_i$ is missing, replace it by the center of $x_i$
and one pad assigned to the $x_i$ block. The center retains a
contact with role 2 even in this case.
\end{itemize}
The pads for test 4 belong to the $y_i$ block.

\subsubsection{Holders, padding and order}\label{five:holders}

A holder consists of a payload $U$, one fresh vertex $q$, and a fence
around $U\cup\{q\}$. A payload is a single pad, a single unused
spacer vertex, a whole Boolean triple, or a whole selector. There
are no internal edges in the payload and no edges from $q$ to its
own payload. Each holder has its own fence.

Order the holders as specified below. Join the vertex $q$ of each
holder to \emph{every} vertex of the immediately preceding holder,
including its fence. For the very first holder use the two vertices
of $P$ and their fence as predecessor. This is the only use of
the all-neighbor outside pattern at a fence.

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\lab in {0/{j-1},4.6/{j}}{
\draw[rounded corners,navy,thick] (\x,0) rectangle ++(3.2,1.4);
\node at (\x+1.6,1.08) {fence $F_{\lab}$};
\node[draw,circle,inner sep=2pt,teal] at (\x+.55,.45) {$q_{\lab}$};
\node[draw,rounded corners,inner sep=3pt,teal] at (\x+2.18,.45) {$U_{\lab}$};}
\draw[thick,rust,->] (3.2,.7)--(4.79,.45);
\draw[thick,rust,->] (7.8,.7)--(9,.45);
\node[above,rust] at (3.9,1.42) {all vertices of the preceding holder see the next $q$};
\end{tikzpicture}
\end{minipage}\end{center}

First take four pad holders, two pads for each vertex of $R$,
then two pad holders, one pad for each vertex of $P$. A pad for a
vertex is adjacent to that vertex. Next visit cells in decreasing
order $N-1,\ldots,0$. Within cell $i$ take blocks in the order
\[
  A_9,A_8,\ldots,A_0,x,y,d,
\]
each followed by a spacer holder denoted by $u_j,u_x,u_y,u_d$
respectively. The cell index is implicit. Use the following blocks.
\begin{enumerate}
\item $A_j$ contains one pad holder for $s_{i,j}^{\cA}$ if $j$ is
odd, two if it is even. Add one more for the first spine position
$(0,0)$. No spine pads are adjacent to track $\cB$.
\item The $x,y$ blocks concern $x_i,y_i$ respectively. First take
the pads assigned to this block by the tests, each in its own
holder. Next give each of the two leaves two private pads, again
with separate holders. End with the holder of the triple.
\item The $d$ block gives each leaf of $d_i$ one private pad in a
separate holder, then takes the holder of the selector itself.
\end{enumerate}
Order pads within a category arbitrarily. All vertices and edges have
now been specified. In particular no names or colors restrict the
legal contractions of this ordinary graph.

\subsubsection{Pathwidth}\label{five:pw}

Assign the local objects of cell $i$, including its holders, and
its track $\cA$ vertices to physical position $i$. Put the track
$\cB$ vertices of cell $i$ at position $i+n$ modulo $N$.
The seventeen signal fences, $P,R$, and the first six holders
are global. All nonglobal edges are inside a physical position or
between cyclically consecutive ones. Indeed, the incidence with
$x_{i+n}$ in test 3 is local after the shift. Test 1 uses the
previous position, including the wrap for missing terms. Both tracks
advance by one physical position when leaving a cell. In particular
there is no edge between the two tracks of a matching.

There are at most $16+10$ holders for the spine pads and their
spacers per cell. The $x,y,d$ blocks, including their spacers, use
at most $7,11,5$ respectively. Each holder has at most 19 vertices.
There are 30 signal vertices per physical position, so fewer
than 980 vertices there. The global set has
$17\cdot14+4+6\cdot16=338$ vertices. Retain the global set
and position zero throughout a scan of two consecutive positions
in the remaining linear order. This is a path decomposition of width
less than $3300$. The graph, the decomposition and the sequences
described below can all be produced in polynomial time.

\paragraph{Distance to bounded bandwidth.}
Delete the first seven vertices of each of the fifteen spine and
test fences, a total of 105 vertices. Order the physical positions
by their distance on the $N$-cycle from the set $\{N-1,n-1\}$.
Keep each distance layer together and put all remaining global
vertices in layer zero. Each layer has at most four positions.
The only surviving global contacts with local vertices are at
the ends of the tracks and the start of the local holder chain,
all in layer zero. Hence every edge lies in one layer or joins
successive layers. Two consecutive layers contain fewer than
$8\cdot980+338<8200$ vertices, which bounds the bandwidth after
these deletions.

\subsection{Soundness}\label{five:sound}

Consider any 5-sequence. Two specified vertices have \emph{met}
if they are in the same part, regardless of other vertices in that
part. We work up to and including the step where $P$ meets, meaning
that the two vertices of $P$ have met. For any signal pair this
terminology has the same meaning. The sequence must reach this
step.

\begin{lemma}\label{five:sep}
Until $P$ meets, and at that step, the following properties hold.
\begin{enumerate}
\item All fence vertices and all holder vertices $q$ stay singletons.
No two different payloads mix, and no payload mixes with anything
outside it.
\item The spine and test roles stay separate. Each such role
meets at least two parts. The pair $R$ has not met. The two
vertices of $P$ have stayed separate from everything outside $P$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use a first violation argument. While the fences are intact, the
seven vertices of either half prevent mixing a fenced set with its
exterior. For each holder, joining its $q$ to any of its payload
would see the fourteen vertices of the preceding fence in red.
The first holder uses the fence of $P$. Hence no such union can
be first, and a holder fence cannot be touched because its set still
has at least two parts. The fence of $P$ itself cannot be touched
before $P$ meets, by Lemma~\ref{five:lock}. The pair $R$ would see
its four private pads and the two different parts of $P$ in red
if it met first. This also keeps its fence intact.

A whole spine role cannot come together. Its new part would see
at least one different pad per cell in red, because the role
contains both tracks. A whole test role likewise sees at least
one distinct payload per cell in red. For roles 0 through 2 use the
selector in that cell, for role 3 the $x_i$ payload and for role 4
a pad. In role 3 a given $x_i$ is seen from at most two of the
$2N$ vertices of the role, so nonedges are also present. All these
counts exceed five. This prevents the first contraction involving
a role fence. The first-violation argument covers the step joining
$P$ as well, since that step only joins its own two vertices.
\end{proof}

A Boolean center cannot have met both leaves in this prefix.
Otherwise the whole triple would see its four private pads and
at least two distinct test roles in red. For $x_i$ these are 2 and
3, including the center-only contact when the literal is missing.
For $y_i$ they are 0 and either 1 in the next cell or 4 in the
last column. Each indicated test vertex is adjacent to a nonempty
proper subset of the triple. Likewise, a selector center cannot
have met all three leaves. Its three private pads and the three
distinct roles 0, 1, 2 would all be red. Meetings, once made,
persist. We can therefore read a consistent partial assignment and
at most two realized options per selector at the end of the prefix.

\begin{lemma}\label{five:order}
Each test pair meets strictly before its own spine pair, and all
spine pairs meet in increasing order before $P$.
\end{lemma}
\begin{proof}
At the meeting of $P$ its two pads and the two still separate
vertices of $R$ give four red neighbors. The last spine pair must
therefore already have met. Otherwise its two parts also distinguish
the vertices of $P$ by the matching.

Go backwards along the spine. Suppose a spine pair meets before
its successor, taking $P$ as successor at the last position. Count
at the very step where the pair first meets. The two successor parts
are distinct red neighbors. A preceding pair, if present, contributes
one if already together and two otherwise. The same holds for
the test at an odd position. Indeed each endpoint of a neighboring
pair distinguishes the two spine vertices. The roles of predecessor,
successor and test are mutually different and different from the
current role, even across a cell boundary. The private pads give
additional distinct red neighbors. Thus the minimum counts are
\[
\begin{array}{l|rrrr|r}
 &\text{pads}&\text{successor}&\text{predecessor}&\text{test}&
 \text{total}\\ \hline
 \text{first}&3&2&0&0&5\\
 \text{other even}&2&2&1&0&5\\
 \text{odd}&1&2&1&1&5
\end{array}
\]
Every contribution of one from a pair forces that pair to have met
earlier. This proves the induction. In particular the count needs
no restriction on the number of other signals sharing the current
part or either neighboring part.
\end{proof}

Consider the moment a test pair meets. Its two spine vertices still
lie in distinct parts by Lemma~\ref{five:order}. They supply two red
neighbors. Each designated pair supplies two further neighbors if
unrealized and one otherwise. Its vertices distinguish the two
test vertices, even if they are now in parts containing additional
vertices. Contributions from different options of a single test
are disjoint because they lie in different holders. For role 3,
$i$ and $i+n$ are distinct. For either missing term there are two
distinct holder contributions regardless of choices.

Only three more red neighbors are available. At least one of the
two alternatives in each of tests 0 through 3 must therefore be
realized. In the last column test 4 has two fixed pads, so the
positive sign of $y_i$ must be realized. At most two selector options
can be realized, so at least one actual position of \eqref{five:hor}
is true. The vertical and last-column requirements follow as well.
Extending the partial assignment arbitrarily gives a satisfying
assignment. This proves soundness.

\subsection{Constructing a complete sequence}\label{five:yes}

Take any assignment to the original variables. Use its column
values and the prefix disjunctions in Subsection~\ref{five:logic}.
We construct a 5-sequence when it satisfies the formula and a
6-sequence otherwise. Only test 4 will use the larger bound.

\subsubsection{Choices, tests and signals}

Join each Boolean center with the leaf of its true sign. In each
selector choose one true position of \eqref{five:hor}, and join the
center successively with the \emph{other} two leaves. This is possible
even in an unsatisfied row because \eqref{five:hor} always holds for
prefix disjunctions. The growing part sees at most two private
pads in red and at most three incident tests. Each untouched test
vertex can see at most two choice parts in red. The holder fences
remain homogeneous to their payloads.

Join the two vertices of every test. In roles 0 through 3 the two
spine vertices cost two in total and the two alternatives cost at
most three by the chosen assignment and selector. At a nonfinal
column test 4 sees three pads, and in a final column its cost is
$2+2+1$ for a true row and $2+2+2$ otherwise. Each Boolean or
selector part still sees at most three test parts and at most two
private pads in red. A singleton pad is incident to at most one
such test. Each spine vertex has at most one test neighbor.

Join the spine pairs in order. The counts of Lemma~\ref{five:order} are
now exact. Previously joined pairs lose one red neighbor when a
neighboring pair meets. Untouched spine vertices see at most
one joined predecessor and one joined test in red. The same
nonincrease applies to the test parts, including any of degree six.

Join $P$ at cost $2+1+2=5$, from the pads, the preceding pair and
$R$. Join $R$ at cost $4+1=5$. The degree of $P$ drops to four.
Close its fence. The first holder's $q$ sees all of $P$ and its
fence, so that link stays complete.

\subsubsection{Processing the holders}

Process holders in order. The preceding holder, or $P$ initially,
has already become a single part, which may also contain earlier
vertices. In a holder reduce the payload to one part, join it to
$q$, then close the fence. We justify all degrees below. The next
$q$ sees the entire current holder uniformly until we combine it
with other completed holders. All vertices outside the holder,
apart from the next $q$, see none of its fence. Any outside part other than the next
$q$ and the preceding part has no edge to the current $q$. Thus if
it sees the payload at all, its relation to the joined part is red.
The preceding part sees the current $q$ and contains a fence vertex
nonadjacent to the payload, so its relation is also red.
Thus Lemma~\ref{five:lock} applies when the joined part has red degree
at most four.

\paragraph{Single pads and the two terminal pairs.}
For a singleton pad or spacer holder the new part sees at most
the preceding part and one pad contact in red before closing.
A completed holder can have a further contact to the following
holder. Combine the first four holders into a single part in order.
They all have the same pad target $R$. Until this combination,
$R$ sees at most four pad parts and $P$. Its original pad relations
were already red. Now close the fence of $R$ and join $R$ to
the four combined holders. Process the two pads of $P$ and combine
them. Join that result to $P$ and then to the part containing $R$.
Throughout, $P$ sees at most two of its own pads, the last spine
pair, $R$, and the contact with the first holder. Every interval
of these completed holders has at most two chain neighbors plus
its pad targets. The resulting part meets only the last spine pair
and the following holder in the support. Absorb this part into
the first completed $A_9$ block, whose spine contact is that same
last pair.

\paragraph{Spine blocks.}
Inside any $A_j$ block combine its completed holders in order.
Each growing interval sees at most two chain neighbors and the
designated spine pair. Every pad was already red to the paired
signal, so no additional degree is needed at the signal. Spacers
remain individual completed holders.

\paragraph{Variable and selector blocks.}
Process the test pads first, leaving each completed holder separate.
Each was red to its own test. Next process all private leaf pads
and combine just these completed holders to one part. Their growing
interval has at most two chain neighbors and two remaining payload
parts (the center part and the one unchosen leaf). During this
operation the center part sees at most its two original private
pad contributions and three tests. The unchosen leaf can gain red
contacts with at most its own two private pads and sees at most
three tests. Combining the private holders cannot increase these
bounds, since each contact is accounted for by a pad incident with
the part in question.

Join the two remaining payload parts. The new part sees at most
the combined private pads and three test parts. Joining $q$ adds
no new neighbor, since its predecessor is precisely the combined
private pads. Close the fence, join the result to those private
pads, and absorb the earlier test pad holders in reverse order.
The growing interval now has at most two chain neighbors and at
most three incident test parts, counting even the missing-term
and unconditional test pads. Indeed an $x_i$ block contacts role
2 and the two vertical tests at $i,i-n$. A $y_i$ block contacts
roles 0 and 4 at $i$ and role 1 at $i+1$. A selector block contacts
roles 0, 1, 2 in its own cell. These lists also explain why the
omitted terms were assigned to particular blocks. The combined
private pad part can gain a chain contact to the newly processed
holder, already counted among its two chain neighbors. The next
$q$, while untouched, has only the immediately preceding holder
as a possible source of a red contact, which is one part whenever
it is combined with earlier holders.

This gives one part per block and spacer. All contacts from tests
to the assigned blocks were red before processing the holders.
Replacing a contacted part by a larger one cannot add a second
contact. The degree bound at every test therefore persists.

\subsubsection{Folding the grid}\label{five:fold}

The fifteen role fences are still intact. Ignore fence edges in the
support counts of this subsection. All unions here are within roles,
so the fence relations stay homogeneous. In particular these unions
cost nothing at any fence vertex.

Here is the list of allowed support edges after the holder stage.
Subscripts on cells are modulo $N$. For readability, a role written
without a cell subscript denotes its copy at cell $i$.
\begin{itemize}
\item The spine goes through $s_0,\ldots,s_9$ within a cell and
then to $s_0$ at $i+1$. We allow the closing edge as an upper bound.
Each $s_j$ sees $A_j$ and each $s_{2k+1}$ sees $t_k$.
\item The holder path goes through
$A_9,u_9,A_8,u_8,\ldots,A_0,u_0,x,u_x,y,u_y,d,u_d$,
then to $A_9$ at $i-1$. Again allow the closing edge.
\item The remaining edges are given by the following table.
\[
\begin{array}{c|l}
 \text{test}&\text{block neighbors}\\ \hline
 t_0 &d_i,y_i\\
 t_1 &d_i,y_{i-1}\\
 t_2 &d_i,x_i\\
 t_3 &x_i,x_{i+n}\\
 t_4 &y_i
\end{array}
\]
\end{itemize}
There are 41 roles in this list, counting the fifteen with fences.
The support is a subgraph of this template by construction. A
listed incidence from one role to another is always a fixed shift
in the cell index. Multiple shifts between the same two roles
are allowed.

\begin{lemma}
All copies of each role can be combined into one part at width five.
\end{lemma}
\begin{proof}
Initially the modulus is $N$. At modulus $2h$, combine the copies
at residues $i$ and $i+h$ for every $0\le i<h$, one role at a time
in the order below. An edge of shift $\delta$ still has shift
$\delta$ after reduction modulo $h$, so the invariant is preserved.
The powers of two allow repetition to modulus one.

A current part of a role not yet processed in this round sees
at most one neighbor per listed incidence. A just-combined part
sees at most one per incidence to an earlier role, since the two
targets coincide modulo $h$, and at most two per incidence to a
later role. There are no edges within any role. Thus with $D$
incidences and $e$ earlier incidences, $2D-e$ suffices for the
new degree. Other support degrees cannot increase in a union.
The table supplies the bounds.
\begin{center}
\begin{tabular}{lccc}
\toprule
Roles, in order & $D$ & $e$ & $2D-e$\\
\midrule
All spacers $u$ &2&0&4\\
All $A_j$ &3&2&4\\
Even spine positions &3&1&5\\
Odd spine positions &4&3&5\\
Tests $t_0,t_1,t_2,t_3$ &3&1&5\\
Test $t_4$ &2&1&3\\
Blocks $x,y,d$ &5&5&5\\
\bottomrule
\end{tabular}
\end{center}
In the last line the two contacts of $x$ with role 3 are counted
separately. Coincidences at smaller moduli can only reduce the
bound.
\end{proof}

\subsubsection{The final template}

Every fenced role now consists of a single part of support degree
at most four outside its own fence. Close its fence and absorb it
using Lemma~\ref{five:lock}. For this application each outside neighbor
is already red to the role. Indeed each spine or test part contains
both tracks and every nonempty contact in the list has a nonedge
on one of the tracks, or comes from a matching. Merging a role
with its fence therefore preserves the outside colors.

At modulus one the template is fixed. For completeness here is
a support-degree certificate. Retain the first name in each
union and read across the rows, using $a/b$ to mean join $a$ and
$b$.
\[
\begin{array}{lllll}
A_0/u_0&A_0/u_1&A_1/u_2&A_2/u_3&A_3/u_4\\
A_4/u_5&A_5/u_6&A_6/u_7&A_7/u_8&A_8/u_9\\
A_9/u_d&t_0/u_y&t_3/u_x&A_0/A_1&A_0/s_0\\
A_2/A_3&A_2/s_2&A_0/s_1&A_2/A_4&s_3/s_4\\
A_2/A_5&A_2/s_3&A_6/A_7&A_6/s_6&A_2/s_5\\
A_6/A_8&s_7/s_8&A_6/A_9&A_6/s_7&s_9/t_4\\
t_2/x&s_9/t_0&A_0/A_2&A_6/s_9&t_3/y\\
A_0/d&A_6/t_1&A_0/A_6&A_0/t_2&A_0/t_3
\end{array}
\]
To verify, at $a/b$ replace the neighborhood of $a$ by
$(N(a)\cup N(b))\setminus\{a,b\}$, update the reverse incidences
and drop $b$. The new degrees, grouped by the same rows, are
\[
\begin{split}
&3,3,3,3,3,\quad3,3,3,3,3,\quad3,3,3,4,4,\quad4,4,4,4,3,\\
&4,4,4,4,4,\quad4,3,4,4,3,\quad4,4,4,4,3,\quad3,2,2,1,0 .
\end{split}
\]
No other support degree can increase. This completes the sequence.

Any satisfying assignment therefore gives width at most five,
and the fence lower bound rules out width four. For every input,
the all-false assignment gives a sequence of width at most six.
Soundness rules out width five on unsatisfiable formulas. We may
supply this all-false sequence with the graph and its path
decomposition. This proves Theorem~\ref{five:main}.

\begin{corollary}
Recognition at threshold five is para-NP-hard parameterized by
pathwidth or by treewidth. Unless $\mathrm P=\mathrm{NP}$, neither
parameter admits an XP approximation with ratio strictly below $6/5$.
\end{corollary}
\begin{proof}
A path decomposition of width $3300$ bounds both parameters. An
approximation with ratio below $6/5$ would return a value below six
on positive instances and at least six on negative instances.
\end{proof}

\FloatBarrier
\Needspace{12\baselineskip}
\section{An exponential approximation gap at bounded pathwidth}\label{sec:gap}

\begin{theorem}\label{gap:main}
There is an absolute integer $C$ such that, for every fixed integer
$t\ge 3$ satisfying $Ct<2^{t-1}$, there is a constant $p(t)$ for
which it is NP-hard to distinguish
\[
  \tww(G)\le Ct \qquad\text{from}\qquad \tww(G)> 2^{t-1}
\]
even given a path decomposition of width at most $p(t)$.
\end{theorem}
\begin{corollary}\label{gap:inap}
Unless $\mathrm P=\mathrm{NP}$, no XP algorithm parameterized by
pathwidth or by treewidth can guarantee output width $2^{o(d)}$
for $d=\tww(G)$. The same holds for a multiplicative approximation
ratio of $2^{o(d)}$, even if the corresponding decomposition is given.
\end{corollary}
\begin{proof}
Let $g(d)$ bound the output. A multiplicative guarantee of
$2^{o(d)}$ gives $g(d)=d\,2^{o(d)}=2^{o(d)}$ as well.
Set $h(t)=\max_{0\le i\le Ct}g(i)$. For every $\epsilon>0$ the terms
with sufficiently large $i$ are at most $2^{\epsilon i/C}$ and
the remaining finitely many terms are bounded by a constant.
Thus $h(t)=2^{o(t)}$. Fix $t$ with $Ct<2^{t-1}$ and $h(t)\le 2^{t-1}$.
On the instances from Theorem~\ref{gap:main} the running time is
polynomial, since the path decomposition also bounds treewidth.
The output distinguishes the two cases, a contradiction.
\end{proof}

\paragraph{Scope and sources.}
We use the blocker and probe schedules, recursive amplification,
bit tests and first compression times of~\cite{lax}. The load argument
in Lemma~\ref{gap:load} adapts~\cite[Lemma~3]{lax} to an alphabet
of five types. We give the details to make the change in the width
bound explicit. Our starting schedule uses shuffles of binary words.
The key change in the graph is to send two walks through a tree for
each interval, with separate markers at the leaves. This lets us
group completed vertices locally. The number of groups at any one
node is linear in $t$, independently of the depth of amplification.
The distinction from the exponential gap in~\cite[Theorem~A]{mw} is
the bound on pathwidth. Here the supplied certificate is a path
decomposition.

\subsection{Schedules}
A schedule consists of events with directed precedence arcs. Some events
are probes, each of a type in a fixed alphabet $\schedAlphabet$. Other events
include distinct opening and closing endpoints of intervals, also called
blockers, each of a type in $\schedAlphabet$. The opening precedes the closing.
A cut of an order is a prefix. A blocker is live if its opening belongs
to the prefix and its closing does not. A probe succeeds if just before
it there is no live blocker of its type. All orders below are total and
respect the arcs. The two terminals are an entry and an exit.

\begin{lemma}\label{gap:base}
From unary 3-Partition~\cite{gj} one can construct in polynomial time a schedule
with five types and the following properties.
\begin{enumerate}
\item All events lie between the terminals by precedence.
The undirected graph of the arcs and the edges joining the two endpoints
of each blocker has a constant-width path decomposition.
\item A successful order exists only for a positive input.
\item For a positive input there is a successful order with at most
$L$ live blockers at every cut. At every cut at most $B$ executed events have an arc
to a future event other than a distinguished non-probe called the collector.
Both $L$ and $B$ are absolute constants.
\end{enumerate}
\end{lemma}
\begin{proof}
We retain the boundaries and the alternating bit tests
of~\cite[Section~1]{lax}. To use only five types, we give every
letter occurrence its own identifier and task. The sizes are then
encoded by a restricted shuffle of binary words. For the general
complexity of iterated shuffle see Warmuth and Haussler~\cite{shuffle}.
We prove the equivalence needed here directly.
Take $3m$ integers $a_i$ of total $mb$ with $b/4<a_i<b/2$.
The target word $(0^b1^b)^m$ is a shuffle of the words $0^{a_i}1^{a_i}$
exactly for a positive input. Indeed, to supply the first $b$ ones,
items that have exhausted their zeros must have total size at least $b$.
They use all $b$ zeros and all $b$ ones, and there are exactly three of them.
Repeat on the suffix. Conversely, for each triple send its zeros and
then its ones, in the same item order.

Make a task for every letter occurrence in every item. Tasks of the
same item are sequential, with an arc from each closing to the next
opening. A task is a blocker of type $*$ enclosing a chain of $h$ probes,
where $h=1+\lceil\log_2(2mb)\rceil$. Its binary word consists of its letter
followed by a distinct fixed-length identifier. Bit $j$, numbered from zero,
uses probe type $(j\bmod 2,\text{bit value})$. Include the chain arcs from
opening through probes to closing.

There is one slot per target letter, delimited by consecutive boundary
probes of type $*$, with adjacent slots sharing their boundary. Put a gate
just after the first boundary and a collector just before the last by
precedence. More precisely, the gate follows the first boundary and
precedes the first task of each item. The last task of each item precedes
the collector, which precedes the last boundary. The gate and collector
may move relative to the slot interiors. The opening-to-closing order of each
blocker is already implied by the intervening probe chain or separator.

Each slot consists of $h$ successive stages, with consecutive stages
separated by ordinary events. Slot endpoints serve as the outer stage
separators. At each separator maintain one blocker of each of the four
bit types, with a different blocker for each separator and type.
Its opening precedes that separator and its closing follows it.
At a stage between separators $D,E$ impose
\[
 D<o_r<E,\qquad D<c_r<E
\]
where $c_r$ closes the old blocker of type $r$ at $D$ and $o_r$
opens the new one at $E$ (the four inequalities say that both events
lie inside the stage). Order the separators chronologically.
For stage $j$ the eligible types are the two of parity $j\bmod 2$,
restricted at $j=0$ to the target letter. For every ineligible type
impose $o_r<c_r$. For two eligible types $r,s$ impose
$o_r<c_s$ and $o_s<c_r$. Start with the four initial openings after
entry and finish with the four final closings before exit.

A type is available in this stage only in a gap $c_r<o_r$.
The cross inequalities forbid gaps for both eligible types, even at
different times in the stage. Either allowed gap can be realized by
opening the other new blockers, closing the chosen old blocker,
executing the desired probe, opening its new blocker and closing the
other old blockers. A stage can also have no gap.

In a successful order each task lies inside one slot, since no boundary
can split its blocker. Its alternating probes occupy strictly increasing
stages and therefore use every stage in order. The first bit checks the
letter and the other bits prevent two distinct tasks from sharing a slot.
Counting tasks gives the required shuffle.

For a positive input use the triple-by-triple shuffle above and complete
one task per slot. Run the gate before the first task and the collector
after the last task, both inside the outer boundaries. There are at most
eight live bit blockers and one task blocker. Only a constant number
of events in nearby stages, the gate, the collector, the current task
and the last completed tasks of the at most three partially used items
can have pending arcs other than arcs into the collector. This proves
the frontier assertion. For example, $L=9$ and $B=100$ suffice.
Indeed, each separator with its four pairs of endpoints accounts
for nine events. The current stage and the two adjacent stages involve
at most four such separators. Outside them it suffices to count the
two terminals, gate, collector, the current task's opening and latest
event, and the most recent task closings of the partially used items.
The other completed items have pending arcs only to the collector.

A path decomposition keeps the terminals,
gate and collector throughout. Process the separator track with a sliding
window of three consecutive separators and their four blockers each,
then each item chain separately, keeping both task endpoints throughout
its probe chain. The boundary arcs to the gate and collector are
covered on the separator track.
\end{proof}

\subsection{Amplification and addresses}
Fix a depth $d$. A depth-zero copy is a single interval with an arc
from its opening to its closing, which are its two terminals.
At positive depth take the schedule from Lemma~\ref{gap:base} and replace
each probe by a fresh copy of depth one smaller. Redirect each incoming
arc to the entry and each outgoing arc from the exit. In particular
an arc between probes goes from one exit to the other entry.
Every copy is spanned by its terminals by induction.

Let $T$ be the rooted five-ary tree with nodes the words over $\schedAlphabet$
of lengths at most $d$. Call a node an address and a leaf a coordinate.
The outer copy has address $\epsilon$. A child replacing a probe of
type $r$ at address $s$ has address $sr$. Many copies can have the same
address. An event retained in a copy is assigned its address.
A blocker of type $r$ in a positive-depth copy at $s$ uses all coordinates
below $sr$. A depth-zero interval uses its own coordinate.
The load of a coordinate is the number of live intervals using it.

\begin{lemma}\label{gap:load}
On a positive input there is a serial order with load at most $L$
at each coordinate, taking $L\ge 1$. On a negative input every order
has load at least $d+1$ at some coordinate and cut.
\end{lemma}
\begin{proof}
Recursively run each replacement as a contiguous block in a successful
order from Lemma~\ref{gap:base}. During such a block the parent contributes
zero to the coordinates of the block because the probe succeeds.
All other coordinates receive only the parent contribution within
this copy. This proves the first assertion by induction.

For soundness the claim at depth zero follows at the cut just after the
opening. In each replacement select a cut witnessing load at least $d$
within that replacement, by induction. In the full order mark the instant
just after the corresponding local event, before the next global event.
Each instant is inside its block's terminal span. Replacing the probes
by these instants and keeping the fixed events gives a legal base order,
even if the replacements interleave. The instants are distinct since
they follow distinct events. Some probe fails. Its parent blocker adds
one to the load at the selected coordinate of that replacement.
\end{proof}

The undirected graph of the expanded arcs and endpoint pairs has pathwidth
bounded in terms of $d$. In each host bag replace a probe by both terminals
of its child. At one such bag insert the child's decomposition, adding
the whole modified host bag throughout the insertion. Make separate
insertions for distinct probes. This preserves the interval of bags
containing each vertex and increases bag size by at most a constant
per level. The construction is polynomial for fixed $d$.

\subsection{Two walks per interval}
For an interval $I$ in a positive-depth copy at $s$, of type $r$,
take the depth-first tour of the subtree rooted at $sr$, starting
and ending at $sr$. Use a single visit for a one-node tree.
For a depth-zero interval take just its coordinate.
Each address occurs at most six times in a tour.
Attach to $I$ two fresh directed paths of events with these addresses,
one event per visit. Add an arc from the last event of the first path
to the opening, and from the closing to the first event of the second
path. For a coordinate $q$ used by $I$, denote the corresponding leaf
events by $O_{Iq}$ and $A_{Iq}$ in the first and second paths respectively.
Thus
\[
 O_{Iq}<\operatorname{open}(I)<\operatorname{close}(I)<A_{Iq}.
\]
Figure~\ref{fig:tours} shows the two tours for one interval.
All precedence arcs have endpoints at tree distance at most two,
including arcs between two replacement blocks. We call all events
including the path events ordinary events from now on.

In a positive serial order run each first tour immediately before
its opening and each second tour immediately after its closing. Call
an interval extended-live from the start of its first tour through the
end of its second. At any coordinate at most $L+1$ extended-live intervals
use it. Indeed, at most one extra tour is currently being run.
At any address $s$, at most $L+1$ extended-live intervals have tours
visiting $s$, since all of them use any one fixed leaf below $s$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.84cm,>=Stealth,font=\small]
\draw[->,navy,thick] (0,0)--(13.45,0);
\draw[teal,very thick] (0,0)--(4.5,0);
\draw[teal,very thick] (8.5,0)--(13,0);
\foreach \x in {0,.45,...,4.51}{
  \fill[teal] (\x,0) circle (1.7pt);
  \fill[teal] (\x+8.5,0) circle (1.7pt);}
\foreach \x/\text in {5.25/{\mathrm{open}(I)},7.75/{\mathrm{close}(I)}}{
  \fill[navy] (\x,0) circle (2.35pt);
  \node[below=2pt] at (\x,0) {$\text$};}
\foreach \x/\text in {2.25/{O_{Iq}},10.75/{A_{Iq}}}{
  \fill[rust] (\x,0) circle (2.7pt);
  \node[below=2pt,rust] at (\x,0) {$\text$};}
\draw[rust,thick] (2.25,.18)--(2.25,1.04)--(10.75,1.04)--(10.75,.18);
\node[rust,fill=white] at (6.5,1.04) {markers at coordinate $q$};
\node[teal] at (2.25,-.92) {first tour};
\node[teal] at (10.75,-.92) {second tour};
\draw[<->,navy] (5.25,.36)--(7.75,.36) node[midway,fill=white] {live};
\end{tikzpicture}
\caption{An interval whose tour subtree consists of a root and five
leaves. Each tour visits the root six times. The marked leaf occurs
once on each tour. Its markers must distinguish this interval from
others throughout the live period. The horizontal axis gives the
precedence order along the interval.}
\label{fig:tours}
\end{figure}

\begin{lemma}\label{gap:pending}
At any cut in this extended serial order and any address $s$, the
executed events there have at most $F$ distinct sets of still unexecuted
outneighbors in the precedence graph, for an absolute constant $F$.
\end{lemma}
\begin{proof}
First ignore the added paths. At each depth at most one copy straddles
the cut, since copies run serially. Only arcs belonging to such copies
can cross. An arc whose tail has address $s$ belongs to a copy at $s$
or its parent. In a straddling positive-depth copy project to the local
base order by counting only finished probe blocks as executed. Every
crossing arc in this copy projects to a crossing arc there, since a
probe tail must already have finished and a probe head cannot have
started. Thus at most $B$ tails per copy have any pending arc other
than one to its collector. A depth-zero copy contributes at most one.
The other tails can have pending sets contained in the at most two
collector vertices. Reinstating the tours introduces at most one
additional crossing path or attachment arc at a time, by consecutiveness.
This changes or adds at most one tail with a nonempty pending set.
For example $F=2(B+1)+6$ suffices.
\end{proof}

\subsection{The graph}
Set $w=2^{t-1}$ and $d=t(w+1)$. In particular $2^t>w+2$.
All edges below are undirected. Use the following disjoint sets.
\begin{itemize}
\item For every ordinary event $v$ and $j\in[t]$ make a fiber
$V(v,j)$ with one vertex $(v,j,x)$ for each $x\in\bits^t$.
For each precedence arc $u\to v$ join all of $V(u,j)$ to precisely
the vertices $(v,i,x)$ with $x_j=1$, for every $i,j$.
\item At each coordinate $q$ make $t$ anchors $a(q,b)$, $b\in[t]$.
\item For each $I,q$ with $I$ using $q$, and each $j\in[t]$, make a
marker group $M(I,q,j)$ with one vertex for each $x\in\bits^t$.
This vertex is adjacent to
\begin{enumerate}
\item every $(O_{Iq},i,y)$ with $y_j=1$,
\item all of $V(A_{Iq},1)$,
\item precisely the anchors $a(q,b)$ with $x_b=1$ among all anchors.
\end{enumerate}
\end{itemize}
There are no other edges. Place fibers at the address of their event,
and anchors and markers at their coordinate. Graph edges span distance
at most two in $T$.

To construct the path decomposition, take the decomposition before adding
tours. Replace every event by its fibers. At a bag containing both
endpoints of $I$, insert a copy of the bag with all tour vertices and
markers of $I$ added. Use a separate insertion per interval. Include
all anchors in every bag. The number of added vertices per bag is bounded
in terms of $t,d$ alone. The decomposition and graph have polynomial
size for each fixed $t$.

\subsection{Soundness}
Suppose a sequence has width at most $w$. Following the compression
time argument of~\cite[Section~3.1, Lemma~4]{lax}, define the time of an event
$v$ to be the first step at which some $V(v,i)$ meets at most $w+2$
parts. At that step some part $P$ contains two vertices of this fiber
differing in a bit $j$. For any arc $u\to v$, every part other than $P$
meeting $V(u,j)$ is red-adjacent to $P$. Thus this fiber meets at most
$w+1$ parts. One step can decrease the number by at most one, so $u$
has strictly earlier time. Break unrelated ties arbitrarily and restrict
the resulting order to the events before adding tours.

For a negative input Lemma~\ref{gap:load} supplies a prefix with at least
$d+1$ live intervals on some coordinate $q$. Consider the partition
at the time of the last event in the prefix. For each of these intervals
$I$, $O_{Iq}$ has already occurred and $A_{Iq}$ has strictly later
time, even when some original event times coincide.

At the time of $O_{Iq}$, the same varying-bit argument gives a $j$
such that $M(I,q,j)$ meets at most $w+1$ parts. This remains true.
Some part $P_I$ thus contains two markers differing at a bit $b_I$.
It is red-adjacent to the part containing $a(q,b_I)$ unless that part
is $P_I$ itself.

For distinct live intervals $I,J$ these witnesses are distinct.
Otherwise the common part contains one marker complete to $V(A_{Iq},1)$
and another anticomplete to that fiber. The fiber would meet at most
$w+1$ parts, contradicting the later time of $A_{Iq}$.
For each of the $t$ anchors its own part and at most $w$ red neighbors
can account for at most $w+1$ distinct witnesses. This gives
$d+1\le t(w+1)$, a contradiction.

\subsection{Completeness}
We refine the grouping by pending outneighbors
from~\cite[Section~3.2, Lemma~5]{lax} by keeping separate groups
at each address. Follow the extended serial order of a positive input.
Keep the anchors singleton. Just before $O_{Iq}$, contract each
$M(I,q,j)$ to one part. Use one growing part at a time, absorbing singletons.
Keep the resulting parts separate until $A_{Iq}$ is processed. Then
absorb them into a single part of spent markers at $q$, shared by all
finished intervals there. At most $(L+1)t$ live marker groups occur at
a coordinate, and each has at most one nonsingleton part even during
these operations.

When an ordinary event is executed, contract each of its $t$ fibers to
one part using the same growing-part rule. After each event coalesce
all executed ordinary vertices according to the triple
\[
  (\text{address},\ \text{fiber index},\
                       \text{set of pending outneighbors}).
\]
Here the index is $j$ in $V(v,j)$, and pending outneighbors are those
in Lemma~\ref{gap:pending}. Previously equal pending sets stay equal upon
deleting the event just executed. Thus only merges are needed.
Perform each coalescence by arbitrary binary merges inside the target
part. At most $(F+1)t$ nonsingleton ordinary parts occur at an address
throughout, by counting the old groups and the current event.

We verify that the many untouched singletons cause no extra red degree.
An unprocessed ordinary vertex sees each completed ordinary part
uniformly, since that part has a fixed index and pending set and the
arcs go forward. The same holds for a partially contracted current fiber
as seen by all later vertices. During coalescence the old groups still
agree on all remaining future vertices. Each future vertex sees every
live marker group uniformly, since only its anchor incidences depend on
the marker word. Spent markers have no future ordinary neighbors.
Unprocessed markers have no processed ordinary neighbors because they
are processed before their first incident event. Within an event and
among all markers there are no edges. The only singleton vertices that
may need to be counted separately are therefore the anchors.
This argument includes singletons left while a fiber is being contracted.

At most $1+6+30=37$ addresses are within distance two of an address.
Every part stays at one address. At each address the total number of
nonsingleton parts and anchors is at most
\[
 (F+1)t+(L+1)t+1+t \le (F+L+4)t .
\]
This bounds red degree by $37(F+L+4)t$. Once every event is processed,
coalesce all parts at each address, anchors included. The same bound
holds because all remaining parts were counted above (each ordinary
fiber and marker group has size at least two).

Finally contract leaf subtrees towards the root of $T$, absorbing
completed child subtrees one at a time into their parent. To see the
bound directly, the part rooted at a node consists of that node and
some whole child subtrees. An original edge leaving it has its outside
address within distance two of the root of the part, since the tree
path exits through that root. There are at most 37 possible outside
addresses. This finishes the sequence and proves Theorem~\ref{gap:main}
with $C=37(F+L+4)$. For instance, the bounds $L=9$, $B=100$ and
$F=2(B+1)+6$ give $C=8177$.

\paragraph{The price of the markers.}
The lower threshold cannot be made constant simply by proving a
better completeness analysis. One marker group and its anchors induce
the incidence graph of all subsets of $[t]$. Suppose this induced
subgraph has a sequence of width $k$. Just before the first merge
involving any anchor, each part of subset vertices varies in at most
$k$ coordinates, so has size at most $2^k$. If two anchors merge,
$2^{t-1}$ subsets distinguish them. If an anchor merges with a subset
part, the $2^{t-1}$ subsets containing that anchor, except those in
the merging part, witness red neighbors. Thus in either case
\[
 2^{t-1}\le (k+1)2^k .
\]
Restricting a sequence to an induced subgraph never increases width.
For $k<t$ take logarithms and use $\log_2(k+1)\le\log_2(t+1)$.
For $k\ge t$ the resulting bound is immediate. Hence even positive
inputs have twin-width at least $t-1-\log_2(t+1)$.

\FloatBarrier
\Needspace{12\baselineskip}
\section{Recognizing twin-width at most two parameterized by treewidth}\label{sec:two}

\begin{theorem}\label{two:main}
There is an algorithm deciding $\tww(G)\le 2$ in
$f(\tw(G))\,|V(G)|^{O(1)}$ time for a computable function $f$.
In particular the problem is FPT parameterized by pathwidth.
\end{theorem}

Depian et al.\ \cite{snp} use bounded multiplicities of types and
extension of witnesses to handle treedepth. Their general Strict NP
theorem cannot extend to pathwidth unless $\mathrm{P}=\mathrm{NP}$
\cite[Section 6.1]{snp}. Here we keep the idea of deleting redundant
objects and extending a witness. We replace their use of bounded-height
trees by a lemma specific to width two. There is no assumption that
components of one type are isomorphic.

Bonnet and Chang \cite{bc} associate to a 2-sequence a tree of cuts.
Each cut is covered by four chain graphs, so all its edges can be
covered by four bags of any given tree decomposition. Theorem~\ref{two:dp}
gives a dynamic program that suffices if deleting four bags leaves
a bounded number of components. A star with subdivided edges shows
why this number need not be bounded initially.

We first prove a deletion rule independently of the algorithmic
evaluation of its types. The key distinction is between a component
that has been completely collected into a part and one that merely
meets that part. We bound the latter multiplicity first.
Subsection~\ref{two:algo} then minimizes the size of the largest
selected component to make every type computation tractable.

\subsection{The interface and its finite tests}\label{two:tests}

Fix a vertex set $S$, possibly empty. We refer to \emph{all} connected
components of $G-S$ as branches. We will select a family $\calB$ of
branches $D$ with $N(D)=S$, where $N(D)$ excludes $D$ itself.
The label of $v\in D$ is $N(v)\cap S$, and its support alphabet $U(D)$
is the set of labels present in $D$. We compare branches with identical
$U(D)=U$. A row is the Boolean function on $U$ associated with a
vertex of $S$, given by membership in the label. Every row takes the
value one at least once. We call a row varying if it takes both values.

\paragraph{Projection.}
At any intermediate partition we may keep a subset of the original
vertices and restrict all later unions to them. We may also keep a
current part as one indivisible object, recording its relations to
the other objects by $0,1,\red$ (empty, complete, red). For a union,
take the union of the sets of entries, using $\red=\{0,1\}$.
Red degree cannot increase by projection. A sequence projected between
two states can therefore be replayed on any identical initial trigraph.
In particular we must preserve any red edges used in the projection.
We may ignore edges between stationary objects if we account separately
for their contribution to red degree.

\paragraph{Tests defining the type.}
A test contracts $D$ in the presence of a few additional objects.
A \emph{pin} stays a singleton and sees $D$ according to a specified
row on $U$. Its allowance is the maximum number of red neighbors it
may have in the test. A \emph{buffer} can participate in unions and
initially has no edges to $D$. We call the buffers and the vertices
of $D$ mobile. All tests require width at most two throughout.

The key to keeping the tests small is to record, for each output part
$Y$, the set of labels of the vertices of $D$ in $Y$. This set may be
empty if $Y$ contains only a buffer. For any row we can now read off
all entries it sees on $Y\cap D$. Together with its entries on the
buffers in $Y$, these determine its color to $Y$. If this color is
homogeneous, it is the same on every earlier piece of $Y$. Thus a
boundary part homogeneous to every output can be omitted from the test
and restored throughout the replay at no cost in red degree.

We use the following three kinds of tests.
\begin{enumerate}
\item With no additional objects, reduce $D$ to one, two or three parts.
\item With one or two pins, each of allowance one, reduce $D$ to one
part. Put no edge between the pins.
\item Use a pin $s$ of allowance one or two and a buffer $A$ red to $s$.
Optionally add a second buffer $T$ red to $A$ and either complete or
anticomplete to $s$. Finish with one mobile part per buffer, keeping
the buffers in distinct parts.
\end{enumerate}
For each choice of input data and each ordered list of mobile output
parts, specify their label sets, the locations of the buffers and all
final colors between parts, including the pins. Record whether this outcome
is attainable. The order only names the parts.

The type consists of $U$ and these answer bits. We only need the bits
when $|U|\le4$, as the insertion proof below will show. For larger
alphabets we record just $U$. Thus for $|S|\le b$ the number of types
is at most
\[
 g(b)=2^{2^b+L},
\]
where $L$ is the maximum number of tests on at most four labels.
Indeed, after ordering the labels we can encode each row by at most
four bits and each output label set by a subset of four indices.

\paragraph{How a test is used.}
Until a specified stopping time the parts meeting $S$, called
\emph{boundary parts}, lie in $S$ and consist of identical rows.
For a test without buffers we can project onto one representative of
each boundary part used as a pin at the end of the projection. These
representatives were always in distinct parts and each has the same
row on $D$ as its entire part. Edges between pins can be ignored,
since the pins never merge. An allowance of one leaves room for one
red neighbor outside the test. With buffers we may need to retain
an entire initial boundary part as the pin, since two of its vertices
may together witness a red edge to a buffer.

\paragraph{Insertion convention.}
A fresh branch waits as singletons until it is processed. While the
boundary parts consist of identical rows this creates no red edge.
If we add its vertices to existing parts and leave all colors between
the old parts unchanged, the old continuation remains valid. In
particular, a part meeting two branches has a nonedge to every other
part outside $S$. Inserting a new branch there cannot spoil a complete
relation outside $S$. Throughout, an edge between parts means at least
one original edge, so it includes a red pair.

\subsection{Two restrictions on simultaneous crossings}\label{two:cross}

Suppose a 2-sequence is given up to a time $b$ with $S$ not yet
joined to anything outside $S$. A part outside $S$ is called broad
if it meets two or more branches. All its edges to other parts outside
$S$ are red. In particular it has at most two such neighbors. A part
is saturated if its red degree is two.

\begin{lemma}[Two branches on one edge]\label{two:through}
Suppose broad parts $X,Y$ have an edge of each of two distinct branches
$D,E$ between them. There cannot be a path in $D$ starting and ending
outside $X\cup Y$, with all internal vertices in $X\cup Y$, entering
through $X$ and leaving through $Y$.
\end{lemma}
\begin{proof}
Suppose such a path exists. Follow the state backwards. Both endpoints
of the part edge are saturated, since each has the other and a neighbor
on the path outside their union. If $X$ splits, $Y$ still has its
external path neighbor. As $Y$ is broad it can have edges to only one
child of $X$. This child contains endpoints of edges of both branches
to $Y$, and is itself broad. Keep that child and $Y$. The path still
provides a segment of the required kind. In detail, stop at the old
exit and take the segment after the last preceding vertex outside
the smaller union. It must enter the retained child since the discarded
child has no edge to $Y$ and the old entry was through $X$.
For a split of $Y$ reverse the path. Other splits preserve the
condition. This reaches the singleton partition with two broad
parts, an impossibility.
\end{proof}

\begin{lemma}[Three parts]\label{two:three}
Suppose each of two distinct branches has a path from $L$ to $R$ with
a nonempty interior entirely in $M$, for three different parts outside
$S$. At some time up to this state there are three broad parts forming
a red path, with no other incident red edges, that together contain
both branches. They are homogeneous to all boundary parts.
\end{lemma}
\begin{proof}
Trace the two paths backwards, keeping the endpoints and interiors.
A split of an end part sends both chosen endpoints to one child since
the broad middle part already has two neighbors. Consider a split of
$M$ into $M_1,M_2$. Count which children the two paths use immediately
next to $L$ and next to $R$.
If both ends use both children, each end had two red neighbors in the
children just before the union. Just after it both ends have only $M$
as a red neighbor. The middle is already saturated to the ends.
There is no edge from these three broad parts to another part outside
$S$. Connectedness proves the assertion.

If one end uses a single child, say $M_1$, it is broad. If the other
end uses $M_1$ as well, then $M_1$ has no remaining degree for $M_2$,
so the entire interiors stay in $M_1$. Otherwise the ends use different
single children. Both paths must cross the edge $M_1M_2$, contradicting
Lemma~\ref{two:through} with exterior endpoints in $L,R$. This exhausts
the cases, and the backwards tracing cannot reach singletons.
\end{proof}

\subsection{Bounding partially collected branches}\label{two:pair}

Consider a graph without one desired extra branch $D^+$. Suppose it has a
2-sequence and we have at least $10^6$ branches of the same type as
$D^+$ with common neighborhood $S$. Call these branches candidates.

First suppose $|U|=1$. Each candidate is a module complete to $S$
and anticomplete to every other branch.
Projecting the given sequence onto one candidate gives a positive
one-part test without pins. Thus we can contract both this candidate
and $D^+$ internally and then join their representatives. Continue
with the old sequence restricted to one vertex of the candidate and
the rest of the graph. The resulting quotient has exactly the required
colors. This also handles $S=\varnothing$.

Henceforth $|U|\ge2$, so $S$ is nonempty.
Stop just before the first union that joins a boundary part with a
part outside $S$, or joins two different rows of $S$. Denote this last
undisturbed state by $b$. Such a union must occur. Through $b$ all
boundary parts consist of identical rows. At the disruptive union,
choose one vertex of each of the two operands witnessing a row
difference. For a union with an outside operand choose any of its
vertices $z$ and use a one-entry of the boundary row. In every
candidate branch, except possibly the branch containing $z$, there
is a vertex distinguishing the two chosen vertices. These vertices are
in the two red neighbors of the result or in the outside operand
itself. Consequently at $b$ one outside part meets at least
$(10^6-1)/3$ candidate branches. Here and below a count bounded by
a real number is interpreted in the natural integer sense.

The following insertion arguments each suffice to finish the proof
when their hypotheses hold.
\begin{enumerate}
\item In Lemma~\ref{two:three}, if both branches are candidates, project
one onto the three parts at the indicated earlier state. Each part
has a constant label there, so $|U|\le3$. Obtain the same reduction
of $D^+$ by the three-part test without pins, with the same labels
and edges only along the path. Join its ends to
the old ends first, then its middle to the old middle. After each
end union the joined end sees at most the two middles in red, and
each middle sees at most two ends. The old colors are restored.
\item Suppose two broad parts $P,Q$ are red-adjacent, homogeneous to
all boundary parts and together contain a candidate meeting both.
If one of them, say $Q$, has red degree one, there is a similar
insertion. Use the test for the two homogeneous pieces, attaching
the $Q$-piece first. Only $Q$ needs spare degree, since the second
union identifies the two neighbors it then has. In this application
$|U|\le2$.
\end{enumerate}
In both cases the recorded label sets are singletons. Consequently
every intermediate piece of the new branch is homogeneous to every
boundary part.

\begin{lemma}[Exposed pair]\label{two:expose}
Suppose two parts outside $S$ have edges between them from $m\ge 3$
different candidates. Unless one of the preceding insertions applies,
at some earlier or equal state there is a pair $P,Q$ of broad parts
with the following properties.
\begin{enumerate}
\item All $m$ candidates lie in $P\cup Q$, meeting both.
\item The only red neighbors of $P$ are $Q$ and a boundary part $s$.
The only red neighbor of $Q$ is $P$.
\end{enumerate}
The chosen $m$ edges run between the two parts at that state.
\end{lemma}
\begin{proof}
Follow the edges backwards while both parts are saturated. When
one splits, the other still has a further red neighbor so only one
child can carry edges to it. Keep this child, which is still broad.
Stop when one part $Q$ has only the other part $P$ as a red neighbor.
This must happen before reaching singletons. Any exit from their union
outside $S$ is through $P$ to at most one part $R$. At most one of the
$m$ branches can use that exit. Indeed, two such branches would each
give a path from $Q$ to $R$ through $P$, by following a path in the
branch to its first exit and using its last visit to $Q$. This gives
the three-part insertion. Thus at least one branch is wholly in
$P\cup Q$. If $P$ has no red neighbor in the boundary we have the
two-part insertion. Otherwise its two red neighbors are $Q,s$, so
there is no exit at all.
\end{proof}

\paragraph{Replaying with two buffers.}
Write $P_i,Q_i,s_i$ for an exposed pair and its red boundary neighbor
at time $i$. Suppose we later have an exposed pair $P_j,Q_j,s_j$
with $P_i\subseteq P_j$, $Q_i\subseteq Q_j$ and $s_i\subseteq s_j$.
Let a candidate $D$ disjoint from the initial pair end entirely in
the final pair. Suppose each piece of $D$ at $i$ is homogeneous to
$s_i$. The vertices of $D$ in $Q_j$ have a common label, and on
$D\cap P_j$ only the row of $s_j$ can vary, so $|U|\le3$.

Use $P_i,Q_i$ as buffers $A,T$ and the whole of $s_i$ as a pin.
First prepare the pieces of $D$ at $i$ by projecting the earlier
history onto $D$. This costs no red degree at the pin by homogeneity,
and both buffers are anticomplete to $D$. Next project the interval
$[i,j]$ onto $D$ and the three retained objects. The buffers stay
distinct and red to one another, $A$ stays red to the pin and $T$
keeps its homogeneous color to it. This gives a two-buffer test.

Replay the corresponding positive test for $D^+$ at time $j$,
using $P_j,Q_j,s_j$ in the same roles. The initial colors agree,
since the row of $s_j$ equals that of $s_i$. Every other boundary
part is homogeneous to each final part of the pair, so the recorded
label sets allow us to restore it throughout. Neither buffer has
edges to the rest of $G-S$. Thus replay works if $s_j$ has a spare
red slot, or if the projection uses only one slot at the pin.
The enlarged pair has exactly its old colors, so we can continue.

\begin{lemma}\label{two:partial}
Unless insertion is possible, at every time through $b$ each outside
part meets fewer than $B=1000$ candidates that are not wholly in it.
\end{lemma}
\begin{proof}
If a part meets $B$ such candidates, it is broad and there are at
most two neighboring parts outside $S$. By connectedness at least
500 candidates have an edge to the same neighbor. Lemma~\ref{two:expose}
gives an exposed pair holding all of this subfamily $\calL$, each
branch meeting both parts. Denote the state of this pair by $j$.

Up to $j$ no member of $\calL$ is wholly in any one part. Take the
first time when some part meets at least 12 members of $\calL$.
Each part then meets at most 22 by binary union. The same argument
gives an exposed pair at a time $i$ no later than this time, involving
at least six members of $\calL$. Its two parts must go to different
parts at $j$, since these six branches remain split. The orientation
is fixed by the persistent red edge to the boundary. From $i$ to $j$
the $P$-part stays red to $Q,s$. The $Q$-part remains homogeneous
to the boundary, and any final boundary part other than $s$ has
the same colors on the two initial roles as at the end. The rows in
the final $s$-part are identical on the candidates, even if it has
incorporated more vertices of $S$.

Choose $D\in\calL$ disjoint from the initial pair and from any second
red neighbor of the initial $s$. These at most three parts exclude
at most $3\cdot22$ choices. There is no variation of any row within
its initial pieces. Variation on a row outside the final $s$ would
survive in the final $P$ or $Q$, contradicting homogeneity. Variation
on the row of $s$ would give an initial red neighbor of $s$ meeting $D$.

Consider the first step in this interval when $P$ absorbs a part $W$
meeting $D$. Since $D$ still meets $Q$ at $j$, the enlarged $P$
contains only a proper portion of $D$. Thus there is
an edge of $D$ to $Q$, the only possible outside neighbor. Immediately
before it that edge goes from $W$ to $Q$. Hence $Q$ loses one red
neighbor in the step, leaving only $P$. The new pair is exposed
and contains all of $D$ by connectedness.

If at any time up to that step an additional red neighbor of $s$
is needed in the projection to the two buffers and $D$, it contains
vertices of $D$. It cannot go into $Q$, which stays homogeneous.
It must disappear into $P$ at this very step, since it persists in
the projection, and this is the first contact with $P$. Therefore
$s$ has a spare slot just after this step. If no additional slot
was needed, allowance one suffices. Apply the two-buffer replay
between $i$ and this new state. This inserts $D^+$.
\end{proof}

\subsection{Collecting whole branches}\label{two:bulk}

Assume none of the insertions so far applies. From the part at $b$
meeting at least $(10^6-1)/3$ candidates, take the family $\calL$
of those wholly inside it. By Lemma~\ref{two:partial} there are more than
$300B$ of them. At the first state $a$ where a part contains at
least $B$ whole members of $\calL$, every part meets at most $4B$
of them. Indeed just before this state every part meets fewer than
$2B$ by Lemma~\ref{two:partial}. Follow that part $P$ by inclusion
from $a$ to $b$. It contains whole branches of alphabet $U$ throughout.
Each varying row of $S$ gives a red neighbor of $P$. There are at most
two such boundary parts, and $|U|\le4$, since distinct labels are
distinguished by the varying rows.

Discard from consideration as donors the branches of $\calL$ meeting
$P$ at $a$ or meeting any other red neighbor of a boundary part with a
varying row at $a$. There are at most two such other neighbors, since
$P$ itself is red to each varying row. This costs at most $12B$ choices.
At $a$ the remaining donors are untouched by $P$, and each of their
projected pieces is constant on every row. Each donor must eventually
be wholly in $P$.

\paragraph{Arrival in one step.}
Suppose some donor $D$ enters $P$ all at once, by a union with $W$.
Before that union, project to $D$ and the boundary parts at that time,
one pin per varying part, omitting all constant rows. Each
varying pin needs at most one red slot throughout this contraction of
$D$ to a single part. Until $a$ the pieces on $D$ are homogeneous by
the donor choice. Afterwards the other slot at the corresponding
boundary representative is used by $P$, which contains a whole
earlier branch. At the union both $W$ and $P$ are red to every varying
pin, so immediately afterwards all those pins have a spare slot
simultaneously. Use the same one-part reduction on $D^+$ with allowance
one at every varying pin. Then join its result to $P$. Since $P$
contains a whole branch with the same labels, this leaves all old
colors unchanged.

\paragraph{Visits to the collecting part.}
Write $P_r$ for the part we follow at time $r$. A branch is
\emph{partial} at $r$ if it meets $P_r$ but is not contained in it.
A \emph{visit} of a donor $D$ is an interval $[x,y]$ in which
$D$ is disjoint from $P_x$, partial at some intermediate state and
contained in $P_y$. We can find ten consecutive visits, with the
end of each the start of the next. Start at $a$ and take the earliest
completion time $y$ among the remaining donors. Each remaining donor
meeting $P_y$ was partial at $y-1$ or is partial at $y$, since we have excluded
arrival in one step. Discard these fewer than $2B$ donors and start
again at $y$. We had more than $288B$ donors to begin with.

Take the interval $I$ from a partial state of the first visit to a
partial state of the last. It contains the eight intervening visits.
At either endpoint $P$ has an edge to another part outside $S$,
so there is room for only one boundary part $s$ containing varying
rows. All such rows already belong to $s$ at the start of $I$.
It stays fixed, since no constant row can join it before the disruption.
Any other red edge from $P$ to the boundary would persist separately
until the end of $I$. Hence throughout $I$, $P$ is red to $s$ and
complete to every other boundary part, as it contains a whole candidate.

\begin{lemma}[No strict overhang]\label{two:overhang}
For a visit $[x,y]$ in $I$, every branch meeting $P_x$ is
contained in $P_y$.
\end{lemma}
\begin{proof}
Let $D$ be the visiting donor and suppose a branch $E$ meets $P_x$
but has a vertex outside $P_y$. At first contact with $D$ write
$P=P_0\cup W$, where $P_0$ is the previous value of the collecting
part. All edges from $P$ outside $S$ go to
a single neighbor $Q$ because of $s$. Both $D$ and $E$ supply such
edges, so $Q$ is broad. The whole part $Q$ must enter $P$ by the
completion of $D$. Choose in $E$ a path from $P_0$ to a vertex still
outside after that completion. It exits $P\cup Q$ through $Q$.
Consequently $Q$ is red both to $P$ and to a part outside their
union.

Immediately before first contact $Q$ is adjacent to $W$ via $D$,
and still has the exterior neighbor. Being broad, it cannot be
adjacent to $P_0$. Take the path segment from its last vertex in
$P_0$ before its first exit from $P\cup Q$, through that exit.
The internal vertices lie in $W\cup Q$, entering through $W$ and
leaving through $Q$. Thus $WQ$ has edges of both $D$ and $E$, so
$W$ too is broad. This contradicts Lemma~\ref{two:through} just before
the union.
\end{proof}

\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small}]
\foreach \x/\name in {0/P_0,3/W,6/Q,9/R}{
  \draw[rounded corners,thick,blueink] (\x-.83,-.73) rectangle (\x+.83,.73);
  \node[text=blueink] at (\x,.98) {$\name$};}
\draw[very thick,greenink] (0,.25)--(3,.25)--(6,.25)--(9,.25);
\foreach \x in {0,3,6,9}{\fill[greenink] (\x,.25) circle(2pt);}
\draw[very thick,orange!85!black] (3,-.32)--(6,-.32);
\foreach \x in {3,6}{\fill[orange!85!black] (\x,-.32) circle(2pt);}
\node[left,text=greenink] at (-.93,.25) {$E$};
\node[left,text=orange!85!black] at (2.05,-.32) {$D$};
\draw[dashed,blueink] (-1,-.95)--(-1,-1.12)--(4,-1.12)--(4,-.95);
\node at (1.5,-1.4) {about to join};
\end{tikzpicture}

{\small The forbidden situation just before first contact.
The green line denotes a path segment. $R$ is its exit part.}
\end{minipage}\end{center}

\paragraph{Choosing when to replay.}
Call $s$ free if its only red neighbor is $P$. We choose
$u<t<v$ in $I$ so that $[u,t]$ and $[t,v]$ each contain a full
visit and either
\begin{enumerate}
\item $s$ is free at both $u$ and $t$, or
\item $s$ is never free on $[u,v]$.
\end{enumerate}
Number the eight visits in $I$ from 1 to 8. Consider the two intervals
spanned by visits 1--3 and 5--7. If $s$ is never free on one of them,
use it as $[u,v]$ with $t$ the end of its first visit. Otherwise take
a free state in each interval as $u$ and $t$, respectively, and let
$v$ be the end of visit 8. Visits 4 and 8 then suffice.

The point of the two visits is to control the branches we must move
when inserting $D^+$. Let $R$ be the union of \emph{all} branches
partial at $t$, including
those outside the candidate family. Lemma~\ref{two:overhang} applied
to a visit in $[u,t]$ shows that none of them met $P_u$. Applied to
a visit in $[t,v]$ it shows that all are contained in $P_v$. Thus
\[
 R\subseteq P_v\setminus P_u.
\]
The donor $D$ of the first of these two visits also satisfies
$D\subseteq P_v\setminus P_u$.

\paragraph{One replay argument for both cases.}
Set $k=2$ in the first case and $k=1$ in the second.
In the second case the other red neighbor of $s$ persists separately
from $P$ throughout $[u,v]$, since joining the two neighbors would
free a slot. In particular that neighbor stays disjoint from $P_v$.

Consider either $H=R$ or $H=D$. At $u$ every part meeting $H$ is
homogeneous to $s$. Indeed it is disjoint from $P_u$, and any other
red neighbor of $s$ is disjoint from $P_v$. All other boundary
vertices are complete to $H$ by its inclusion in $P_v$. These facts
give the following reduction with one buffer.
\begin{enumerate}
\item Keep $P_u$ as a buffer red to the fixed pin $s$. It has no
edges to $H$, since $H$ is a union of whole branches disjoint from
$P_u$. Prepare the pieces of $H$ at $u$ using the earlier history
restricted to $H$. This creates no red edge to the pin.
\item Project $[u,v]$ onto the buffer, $H$ and $s$. The pin uses at
most $k$ red slots, since for $k=1$ its other red neighbor is omitted
throughout. All mobile vertices finish in the buffer, which keeps
its red edge to $s$.
\end{enumerate}
For $H=D$ this is a positive one-buffer test, so the same reduction
is available for $D^+$. For $H=R$ we use the projection itself.

Project the old sequence away from $R$ and run it up to $t$, leaving
$R$ and $D^+$ as singletons. This is safe even for $R$ since $s$
is fixed from $u$ to $t$, earlier boundary parts refine those at
$u$, and there are no edges from these branches to other branches.
At $t$ the remaining part $A=P_t\setminus R$ contains $P_u$ and
consists of whole branches. It has no neighbor outside $S$ among the
other parts, is red to $s$ and is complete to the remaining boundary.
The pin has at least $k$ slots available for the reduction, counting
the one used by $A$.

Use $A$ as the buffer to put back $R$ by its projected sequence
(skipping this step if $R=\varnothing$), then use $A\cup R$ as
the buffer to insert $D^+$. Each reduction preserves
all colors of the projected quotient. We can therefore finish with
the old continuation projected away from $R$, carrying the added
vertices in the descendant of $A$.

\begin{theorem}[Deletion rule]\label{two:deletion}
If at least $10^6$ other branches with the same neighborhood and
type as $D^+$ remain, deleting $D^+$ preserves the answer to
$\tww(G)\le2$.
\end{theorem}
\begin{proof}
Restriction gives one implication. The insertion arguments give
the other, including when $S$ is empty. We use the answer bits only
after bounding the alphabet by four. Thus when $|U|>4$ the sequence
on the remaining graph is itself impossible.
\end{proof}

\subsection{Finding a reduction and evaluating all tests}\label{two:algo}

For a tree decomposition $\calD$ of width $w$, let $q$ bound the
number of connected components after deletion of the union of any
at most four bags, including zero bags.

We use the same observation twice, first to enumerate cuts and
then to find families of branches. Two vertex sets \emph{touch}
if they intersect or an edge joins them.

\begin{lemma}\label{two:helly}
In any tree decomposition, some bag meets every member of a given
family of pairwise touching connected vertex sets.
\end{lemma}
\begin{proof}
The bags meeting a connected set form a subtree. Touching sets give
intersecting subtrees, since every edge lies in some bag. Now use
the Helly property of subtrees.
\end{proof}

\begin{lemma}\label{two:small}
For a graph $F$ supplied with such a decomposition one can decide
$\tww(F)\le2$ in $f_0(w,q)(|V(F)|+|\calD|)^{O(1)}$ time.
The same is true for the tests of Subsection~\ref{two:tests} on
a branch inducing $F$, with at most four labels on the branch.
\end{lemma}
\begin{proof}
We reduce both problems to finding a segment of a 2-sequence in an
ordinary graph. We prescribe the starting partition and the colors
and label sets of at most four terminal parts. For ordinary recognition
we start with singletons and ask for one part, accepting the empty
graph separately.

For a test, give each pin of allowance one a common additional red
neighbor, a stationary dummy with no other edges. Its red degree is
at most two. We now have at most four additional objects, counting
pins, buffers and the dummy. Replace each by two nonadjacent copies
with identical adjacencies to $F$. For a homogeneous pair of objects put all or none
of the edges between their copies. For a red pair put just the edge
between the two first copies. Merge the two copies of each object
in any order. Each intended red pair contributes at most one red
neighbor to any current part, so this is a prefix of width at most two.
Prescribe the resulting partition as the start of the segment.

Give both copies of each object the same private label, distinct from
the labels on $F$. The terminal label sets specify where the buffers
go and require each pin and the dummy to remain alone. Since parts
only grow, this ensures stationarity throughout. The dummy implements
exactly the required allowances. In all three kinds of tests there
are at most four terminal parts, including the stationary ones.
Consequently any successful segment extends to a full 2-sequence.
After any further union at most three parts remain, so the red
degree bound holds automatically. This lets us use the auxiliary tree of the full
sequence even though we only search for the prescribed segment.

To enumerate its possible cuts, take all unions $W$ of at most four
bags and place each vertex of $W$ and each component of $F-W$ on
either side independently. Place the at most eight added vertices
freely. This gives at most
\[
 (1+|\calD|)^4\,2^{4(w+1)+q+8}
\]
choices. Indeed, the endpoint sets of any two edges of a chain graph
touch, by nesting of neighborhoods. By Lemma~\ref{two:helly} a single
bag meets every edge of the chain graph restricted to $F$. Thus the
enumeration includes every cut covered by four chain graphs, in
particular every auxiliary cut by Subsection~\ref{two:cuts}.

On either side of an enumerated cut, a vertex outside $W$ and the
added set sees only vertices of those sets across the cut. Hence
there are at most $2^h+h$ distinct neighborhoods in either direction,
where $h=4(w+1)+8$. Add the singletons and the whole vertex set,
and omit the empty set. Theorem~\ref{two:dp} applied to this family
gives the claimed bound.
\end{proof}

\paragraph{Finding a large family.}
Set $b_0=w+1$ and
\[
 M=\max\{b_0+1,\ 10^6 g(b_0)+1\}.
\]
Suppose at least $M$ branches have the same exact neighborhood $S$.
Then $S$ lies in one bag. For $S\ne\varnothing$ apply
Lemma~\ref{two:helly} to all sets $D\cup\{s\}$ with $D$ one of
these branches and $s\in S$. They are connected and pairwise touch,
since each $s$ has a neighbor in every branch. A bag missing even
one $s$ would have to meet all $M$ disjoint branches, which is
impossible.

Enumerate the subsets $S$ of individual bags, including $\varnothing$.
Find the smallest integer $d$ for which some such $S$ has at least
$M$ components $D$ of $G-S$ satisfying $N(D)=S$ and $|D|\le d$.
If it exists, select any $M$ of them for this $S$. The common bag
argument shows that $d$ is minimum over all choices of $S$.

\paragraph{Why the tests do not recurse.}
Take any selected branch $D$ and restrict the decomposition to $D$.
Suppose deleting at most four restricted bags leaves more than
\[
 q_0=M\,2^{5b_0}
\]
components. In the current graph the neighborhood of each lies in
$S$ together with the original four bags. At least $M$ components
therefore have the same exact neighborhood $S'$. They are components
of $G-S'$ and all have size strictly less than $|D|\le d$.
This contradicts minimality. Thus Lemma~\ref{two:small} applies to
each selected branch with $q=q_0$. Compute their types. At least
$10^6+1$ have the same type, so delete one by
Theorem~\ref{two:deletion}.

\paragraph{Termination and complexity.}
Restrict the bags to the remaining graph and repeat, keeping $M$
fixed. If no suitable $d$ exists, deleting up to four bags leaves at
most $q_0$ components by the same pigeonhole argument, now using
only the four bags to bound the possible neighborhoods. This includes
deleting zero bags. Apply Lemma~\ref{two:small} to the remaining graph.
There are at most $n$ deletions.

We may assume a decomposition has at most $n+1$ bags. Root its tree
and contract any edge whose child bag is contained in its parent bag.
In the resulting tree every nonroot bag introduces a vertex absent
from its parent. The connectedness condition makes these vertices
distinct. Thus a decomposition of width $w$ in this form gives running
time $f(w)(n+1)^{O(1)}$. Starting with the graph alone, use increasing
guesses in~\cite{tw} to obtain a decomposition of width
$O(\tw(G)+1)$ in FPT time. This proves Theorem~\ref{two:main},
including the pathwidth bound since $\tw(G)\le\pw(G)$. To test equality
to two one can additionally exclude width at most one by the algorithm
of Ahn et al.\ \cite{ahn}.

It remains to prove the dynamic programming result used in
Lemma~\ref{two:small}. We first describe the cuts supplied by a
2-sequence. We then show how a bounded number of vertices on each
side lets us combine the histories of the children of a cut.

\subsection{Auxiliary cuts and their histories}\label{two:cuts}

We use the auxiliary partitions of Bonnet and
Chang~\cite[Section~3]{bc}. We recall the construction because the history of the cuts
will be essential. Index time in the direction of unions. At time $i$ let
$\cP_i$ be the partition and $R_i$ its graph of red edges. This graph is a
union of paths and cycles. Mark as $E_i$ the edges whose endpoints both
have red degree two, except in cycles of length three or four.

Fix $BC\in E_i$. Follow the red edges between subparts of $B$ and $C$
backwards. Stop at the first earlier state $h$ where there is no longer
exactly one such edge with both ends of red degree two. At $h$ there is
either no edge across $B,C$, or exactly one, with exactly one endpoint
of red degree one. In the latter case call this endpoint $F$ the
\emph{fringe} of $BC$. In the former case the fringe is empty. At all
times from $h+1$ to $i$ there is a unique red edge across $B,C$, with
both ends saturated, meaning of red degree two. Its endpoints follow
inclusion as time advances. A nonempty fringe stays in its endpoint's
line of descent. These facts follow from the unique-lift argument of
\cite[Section 3.1 and Lemma 3.6]{bc}.

For each component $K$ of $R_i-E_i$ initially assign each of its parts
to $K$. For every marked edge, transfer its fringe to the component
of the opposite endpoint. Fringes in the same part are disjoint.
Discard empty sets. The auxiliary partitions $\auxA_i$ so obtained have
the following properties \cite[Observation 3.4 and Lemmas 3.5, 3.7,
3.9]{bc}.
\begin{enumerate}
\item They coarsen from the singleton partition to the one-part
partition. Each new block is a union of at most five previous blocks.
Suppressing repetitions gives a rooted tree of sets of arity at most five.
\item Each block $X\in\auxA_i$ meets at most four parts of $\cP_i$.
The bipartite graph of the cut $(X,\overline X)$ is covered by at most
four chain subgraphs, as shown in the proof of Lemma 3.5 of \cite{bc}.
A chain graph has nested neighborhoods on each side.
\end{enumerate}
The component $K$ for $X$ has at most two incident marked edges, called
its \emph{boundary edges}. Indeed, in a long path the components are
the two end pairs and the intervening individual parts, and in a long
cycle they are individual parts. In the other cases there is no boundary.

For the rest of the proof fix a side $X$ and write $Z=V(G)\setminus X$.
A current part is \emph{pure} on its side if contained there, and
\emph{mixed} if it meets both sides. A \emph{crossing red edge} below
means an edge between a pure $X$-part and a pure $Z$-part. A line of
edges follows the two endpoints by inclusion, allowing either endpoint
to absorb other parts.

\begin{lemma}\label{two:history}
For an auxiliary block $X$ formed at time $i$, up to and including $i$,
the following hold.
\begin{enumerate}
\item Every mixed part is saturated. There are at most two births of
mixed parts by joining opposite pure parts.
\item The crossing red edges are the union of at most six lines of
edges, each present on one interval of time.
\end{enumerate}
\end{lemma}
\begin{proof}
Give each part at time $i$ its original side according to membership in
$K$, before fringe transfers. At earlier times give each part the original
side of its time-$i$ container. A vertex changes side only in a nonempty
boundary fringe. Such a fringe $F$ is a whole part at its stopping time
$h$. An earlier or later part intersecting it is contained in $F$ or
contains $F$, by laminarity. Thus a birth of a mixed part uses a whole
previously unmixed fringe, possibly together with more vertices if two
fringes of the same original part have been joined. It is after the
stopping time of that fringe. The descendant containing the fringe is
then a saturated endpoint of the unique red edge for its boundary.
Each birth uses at least one new fringe, proving the first assertion.

List the following lines, retaining only edges with pure endpoints
on opposite actual sides.
\begin{itemize}
\item For each boundary, take its unique red line after its stopping time.
\item For each nonempty boundary fringe $F$, while $F$ itself is still a
part strictly after its stopping time, take both red edges incident to it.
They persist along lines, since $F$ stays saturated and its two neighbors
cannot coalesce while $F$ is unchanged.
\end{itemize}
The purity restriction gives an interval on each line. We verify coverage.
Call a pure part flipped if its actual side differs from its original one.
If a flipped endpoint contains a whole fringe strictly after its stopping
time, it is either that fringe or the union of the two transferred
fringes of one container. In the latter case both stopping times have
passed, and the two unique red lines towards the two distinct opposite
containers exhaust its red degree. So these cases are covered.

Any remaining flipped endpoint is a subpart of a fringe at or before
that fringe's stopping time. Its red neighbor must be inside the same
fringe or in the opposite time-$i$ container, by persistence of red up
to the stopping time. The former gives no crossing. In the latter case
a crossing requires the other endpoint to be flipped as well. If it
too is an early subpart of a fringe, that fringe has its unique red
neighbor at its stopping time in a third container, a contradiction.
Finally, with neither endpoint flipped, the two containers give a boundary
edge. At or before its stopping time all red edges between the containers
have one endpoint inside its fringe, if there are any. This leaves only
the listed unique line.
\end{proof}

\subsection{A finite record on one side}\label{two:record}

We will search for a segment of a 2-sequence from a given partition
$\cP_0$ to a prescribed quotient on at most four parts. Here we
restart the time index at the beginning of the segment. Each vertex
carries one of at most eight labels, four for the branch and four
for the additional objects in a test. The target
specifies the colors between its parts and the set of labels present
in each. For ordinary recognition we use a single label.

The projection of a partition onto $X$ consists of its nonempty
intersections with $X$, called \emph{pieces}. The $X$-type of a vertex
of $X$ is its neighborhood in $Z=V(G)\setminus X$. Define $Z$-types
symmetrically. Write $r\ge1$ for an upper bound on both numbers of
types. The \emph{support} of a set on one side is the set of its
types. The two supports determine the color of a rectangle across
the cut, namely the set of entries occurring in it.

\paragraph{Anchors.}
Choose a fixed set $A_X\subseteq X$ of at most twelve vertices,
called anchors. A piece is visible if it contains an anchor and
hidden otherwise. We name each visible piece by its intersection
with $A_X$. This lets us follow it even as it absorbs hidden pieces.
For a witnessing sequence we want each of the following pieces
to be visible at every state.
\begin{enumerate}
\item The $X$-piece of every mixed part.
\item Every pure $X$-part with a red neighbor pure in $Z$.
\item All $X$-pieces once there are at most four of them.
\end{enumerate}

\begin{lemma}\label{two:anchors}
On the auxiliary tree of a full 2-sequence we can choose such anchors
so that every anchor of an internal node is an anchor of one of
its children.
\end{lemma}
\begin{proof}
First work at one cut. Until there are at most four pieces,
Lemma~\ref{two:history} applies, since the block already meets at
most four parts when it occurs in the auxiliary partition. Mark one
vertex in $X$ at each birth of a mixed part and one at the start of
each crossing line. These at most $2+6$ vertices stay in the respective
parts as they grow. Mark one vertex of each piece when at most four
remain. This gives a hitting set of size at most twelve for all pieces
required to be visible.

Now choose anchors from the leaves upwards. A required piece meets
each child it intersects in a required piece there. Indeed, a part
extending outside the child is mixed there. For a part contained
in the child, a crossing to $Z$ is still a crossing, and the child
has at most as many pieces as the parent. Thus the union of the
child anchors hits all required pieces. Since the pieces over time
form a laminar family, the inclusion-minimal required pieces are
disjoint. There are at most twelve by the hitting set just exhibited.
Select one child anchor in each of these minimal pieces.
\end{proof}

\paragraph{The record of a state.}
A record describes a partition on $X$ and the information it needs
from outside $X$. It contains the following data.
\begin{enumerate}
\item The partition of $A_X$ induced by the visible pieces. For each
such piece store its $X$-support and label set. Store the colors
between visible pieces inside $X$.
\item For each visible piece $P$ store the $Z$-support $O(P)$ of
the outside portion of its part, called its attachment. An empty
support means the part is pure. Hidden pieces have no attachments.
\item Store the union $H$ of the $X$-supports of the hidden pieces
and the union $U$ of the $Z$-supports of the parts disjoint from $X$.
\item For each visible piece $P$ store a number $c(P)\in\{0,1,2\}$
bounding the number of red neighbors of its part among hidden pieces.
\end{enumerate}

A partition of $X$ \emph{realizes} the record if its internal data,
including $H$, are correct and it passes the following checks, taking
$O$ and $U$ as given. In computing a color from a hidden piece to
a visible one, include the entries to the latter's attachment.
\begin{itemize}
\item Each hidden piece is homogeneous to each individual type in
$U$ and has at most two red neighbors among the pieces of $X$.
\item For each visible $P$ its red count to hidden pieces is at most
$c(P)$.
\end{itemize}
The first condition permits different entries for different types.
We defer counting red edges between visible parts until one of them
becomes hidden at a larger side or we reach the root. In particular
we never need to compute the color between two attachments from
their supports.

\paragraph{Records of a witness.}
For a full 2-sequence and the anchors of Lemma~\ref{two:anchors}, use
the actual supports and colors. For a visible piece $P$ let $T$ be
its full part. Set $c(P)=0$ if there are no hidden pieces. Otherwise
set
\[
 c(P)=2-\bigl|\{T'\text{ red-adjacent to }T:
                  T'\text{ is not a hidden piece of }X\}\bigr|.
\]
When there are hidden pieces, this value covers the red neighbors
among them and also any unused degree. For a mixed part the bound
is exact. Indeed, if
there are hidden pieces there are more than four pieces, so
Lemma~\ref{two:history} gives saturation. Every hidden piece is pure
and has no red edge to a part disjoint from $X$. Thus the projected
partition realizes this record.

\paragraph{Words of records.}
Compress each maximal interval with the same record to one occurrence.
Between successive records put a bit allowing one projected union if
the bit is one and none if it is zero. In a witness put a one exactly
when the step changing the record joins two pieces of $X$.
A \emph{realization} of a word starts at $\cP_0$ restricted to $X$.
Within an occurrence it may perform any number of unions preserving
the record. Between occurrences it may stay put or perform a single
union if permitted. All partitions must realize their respective
records. Allowing a stationary step even when the bit is one will
let us perform unions invisible to a child before advancing a parent
record.

\begin{lemma}\label{two:bounded}
For a fixed auxiliary cut and fixed anchors as above, the word of a
witness has length $O(r+1)$. A list containing all such words can be
enumerated in $2^{O((r+1)\log(r+2))}$ time, apart from polynomial
preprocessing of the graph.
\end{lemma}
\begin{proof}
The partition of the anchors coarsens at most eleven times. While
it is fixed, each visible piece and its attachment grow by inclusion.
Their supports, label sets and the colors between visible pieces
only gain entries. Both $H$ and $U$ only lose entries. Thus these
fields change $O(r+1)$ times.

We check that the numbers $c$ add only constantly many changes
beyond these. While there are hidden pieces the crossing lines of
Lemma~\ref{two:history} apply. Split time also at their starts and
ends and whenever two of their endpoints or an endpoint and an
anchor first lie in the same part on their common interval. There
are constantly many such events by coarsening. For a pure visible
part this fixes the number of red neighbors disjoint from $X$.
Its colors to other visible parts are read from the recorded
rectangles and their attachments, since it is itself pure.

Consider a mixed part while there are hidden pieces, during a step
preserving all fields other than $c$. If the projection onto $X$
is unchanged, its red count to
hidden pieces is fixed by its unchanged attachment support. Otherwise
two parts meeting $X$ are joined. They cannot both be mixed, since
that would join anchor classes. Thus the projection onto $Z$ and
the pairing of outside pieces with visible pieces stay fixed.
The mixed part keeps its colors to all parts disjoint from $X$ and
to other visible parts. Indeed its inside support and the recorded
inside colors are unchanged, and the outside pieces themselves are
unchanged. Saturation now fixes its red count to hidden pieces.
When there are no hidden pieces all the numbers are zero.

For example, $10^6(r+1)$ bounds the length for the at most eight
labels used here. There are at most twelve intervals of fixed anchor
partition, each with at most $26r$ support bits, 96 label bits and
132 color bits, and fewer than 500 extra events involving line
endpoints. To enumerate words, guess the length and the anchor
partitions with their change times. Within each interval specify
each monotone bit by its initial value and at most one change time.
This costs $O((r+1)\log(r+2))$ bits in total. The numbers $c$ and
the union permissions cost only constantly many bits per record.
\end{proof}

\subsection{Combining records}\label{two:combine}

Let $X=X_1\mathbin{\dot\cup}\cdots\mathbin{\dot\cup}X_p$ with
$2\le p\le5$. Write $A_i=A_{X_i}$ and $B=\bigcup_i A_i$, and
require $A_X\subseteq B$. We first explain how to combine a single
record from each child into a proposed parent record. The tests
below use only the records and the graph. Their purpose is to work
for \emph{any} realizations of the child records.

\paragraph{Grouping visible pieces.}
Guess a partition of $B$ whose restriction to each $A_i$ is the
recorded partition there. Each class specifies a group of visible
child pieces, at most one per child. Unite the pieces in each group
and keep all hidden child pieces separate. Groups meeting $A_X$
remain visible. Call the other groups newly hidden. Use the proposed
parent attachment for each surviving group and the empty attachment
for each newly hidden group.

Check the parent anchor partition, supports, label sets and internal
colors by taking unions. For example, to find the color between two
groups use the recorded colors within each child and all rectangles
between different children. For a rectangle from $X_i$ to $X_j$ the
two child supports suffice, since each type specifies adjacency to
every vertex of the other child. To convert an $X_i$-support to an
$X$-support, restrict neighborhoods to $Z$. The parent $H$ is the
union of the converted $H_i$ and the supports of newly hidden groups.
For the checks below, keep the constituent supports of each group
until all comparisons with the children are complete.

\paragraph{Checking the outside data.}
For each child $i$ check the following equalities, converting all
outside types to types towards $X_i$ by restricting neighborhoods.
\begin{itemize}
\item The attachment of its piece in a group consists, in support,
of the other pieces of that group and the parent attachment of the
group.
\item $U_i$ is the union of the parent $U$, the hidden supports
$H_j$ for $j\ne i$, and the supports of all groups missing child
$i$, including their attachments.
\end{itemize}
Here a group misses child $i$ if it contains no piece from $X_i$.
For each such group check also that the group with its attachment is
homogeneous to each individual type in $H_i$.

These checks ensure that a hidden piece $D$ of child $i$ has no
red neighbor among parent pieces missing $i$. Indeed, let $Q$ be
such a piece, including any attachment. Each vertex of $Q$ has a
type in $U_i$, so it is homogeneous to $D$. Conversely each vertex
of $D$ is homogeneous to $Q$ by the extra check for a group, or
by the other child's condition on hidden pieces if $Q$ was hidden
there. Constancy in every row and every column makes the entire
rectangle constant. For groups meeting $i$ the first equality
preserves exactly the colors to $D$. Moreover the restriction of
the parent $U$ is contained in $U_i$. Thus $D$ still satisfies both
local conditions for a hidden piece at the parent.

\paragraph{Accounting for red neighbors.}
For a group $P$ let $b(P)$ be the sum of the numbers $c$ of its
constituent child pieces. This bounds its red count to all pieces
already hidden in the children, by the preceding argument. Write
$\mathcal N$ for the newly hidden groups and $\mathcal V$ for the
surviving groups. Let $\rho(P,\mathcal J)$ count red neighbors of
$P$ in a set of groups $\mathcal J$, including attachments in the
color calculation. We only use this when one endpoint is newly
hidden, so one attachment is empty. Require
\[
\begin{aligned}
 b(P)+\rho(P,\mathcal N\cup\mathcal V)&\le2
      &&(P\in\mathcal N),\\
 b(P)+\rho(P,\mathcal N)&\le c(P)
      &&(P\in\mathcal V),
\end{aligned}
\]
where $c(P)$ in the second line is the proposed parent bound.
Also require every newly hidden group to be homogeneous to each
type in the parent $U$. These checks give exactly the needed bounds
for a realization of the parent record.

\begin{lemma}\label{two:group}
If the checks pass, grouping any child realizations as prescribed
realizes the parent record. At each state of a witnessing sequence
the records defined above pass the checks with the actual partition
of $B$.
\end{lemma}
\begin{proof}
The first assertion follows from the checks. For the second,
every part meeting several children is mixed at each such child,
so the grouping recovers the true partition on $X$. The support
equalities follow by restriction. Every hidden piece has no red
neighbor disjoint from its side, proving the homogeneity checks.

It remains to check the two inequalities. For a group whose full
part extends beyond any one child it meets, each contributing
child bound is exact by mixedness. For a full part contained in
one child, the only possible excess in $b(P)$ is the unused red
degree of that part, counted just once. This proves the first
inequality. For a surviving group the parent bound includes this
unused degree whenever the part is pure and there are hidden
pieces. If the part is mixed the count is exact, and if there
are no hidden pieces all contributions vanish. This proves the
second inequality.
\end{proof}

\paragraph{Aligning words.}
To combine the words, align the parent and child words in columns,
repeating records as needed. Each word starts at its first record
and ends at its last. From one column to the next it stays at its
current occurrence or advances by one. In each column choose a
partition of $B$ and perform the checks of Lemma~\ref{two:group}.
Initially this partition must be the restriction of $\cP_0$ to $B$.
Require also that each part of $\cP_0$ meeting several children
contains an anchor of every child it meets. Thus the grouping of
the initial child partitions gives exactly $\cP_0$ restricted to $X$.

For a child that advances, read the permission bit on that step.
A child that repeats its record has permission zero across this
step. At the parent, a repeated record allows a union preserving
it, just as within a single occurrence. Use the following rules.
\begin{enumerate}
\item If the partition of $B$ stays the same, at most one child
may have permission one. If it does, the parent must allow a union.
\item Otherwise the partition of $B$ must join exactly two classes.
The parent must allow a union. Each child represented in both
classes must advance with permission one, and all other children
must have permission zero.
\end{enumerate}
Omit steps where all words and the partition of $B$ stay fixed.

\begin{lemma}\label{two:align}
An accepting alignment and realizations of the child words give a
realization of the parent word. Conversely the words of a witness
admit an accepting alignment.
\end{lemma}
\begin{proof}
Within each column run the unions internal to the current child
occurrences one child at a time. If an occurrence is repeated over
several columns, run all its internal unions in its first column.
Such a union preserves the child's anchor partition, hence involves
at least one hidden piece. That piece is separate at the parent,
so this is a single parent union. Lemma~\ref{two:group} ensures
that the parent record remains valid throughout.

Across a step of the first kind the same reasoning applies to the
one possible child union. Across a step of the second kind join
the two specified groups. In each child meeting both, the change
of anchor partition forces its realization to join exactly the
two corresponding pieces. Every other child keeps its partition.
Thus the single parent union realizes all the required changes
simultaneously. The checks in the next column give its new record.

Conversely, align the records along the witnessing sequence and
use its partitions of $B$. Delete consecutive identical columns.
A global union joining two classes of $B$ forces precisely the
child unions of the second rule. Otherwise it can join two pieces
in at most one child, since two parts each meeting two common
children would both contain anchors. A projected union that
preserves a child's record needs no permission at that child.
If the parent record changes in the same step, the parent bit
still permits the union. This proves the first rule as well.
\end{proof}

\subsection{The dynamic program}

\begin{theorem}\label{two:dp}
Let $\cF$ be a family of nonempty subsets of $V(G)$ containing
the singletons and $V(G)$, with at most $r$ types on either side
of every cut. Given a starting partition $\cP_0$ and a target
quotient on at most four parts with colors and label sets as in
Subsection~\ref{two:record}, one can search for a width-two segment
between them in time
\[
 2^{O((r+1)\log(r+2))}(n+|\cF|)^{O(1)}.
\]
Every returned segment is valid. The search succeeds whenever such
a segment occurs in a full 2-sequence whose auxiliary tree uses
only sets of $\cF$.
\end{theorem}
\begin{proof}
Process the members $X$ of $\cF$ in increasing order of size.
For each choice of at most twelve anchors and each word from
Lemma~\ref{two:bounded}, keep a Boolean table entry. At a singleton,
check every record directly on its only partition, staying put at
every step. At a larger set
try all partitions into two to five smaller members of $\cF$ and
all choices of accepted child entries. Accept a parent entry if
the anchor containment and alignment tests succeed.

At $X=V(G)$ require $U$ and all attachments to be empty throughout.
For each visible piece require its number of visible red neighbors
plus $c$ to be at most two in every record. In the last record
require $H=\varnothing$ and check the prescribed colors and label
sets up to a bijection of the parts. By Lemma~\ref{two:align} each
accepted entry has a realization. At the root all degrees are now
checked and every terminal piece is visible. This proves soundness.
The choices witnessing acceptance let us recover the unions by
following the construction in that lemma.

For completeness choose the anchors of Lemma~\ref{two:anchors}
on the full auxiliary tree and keep the records only on the desired
segment. By Lemmas~\ref{two:bounded}, \ref{two:group} and
\ref{two:align}, induction up the tree accepts their words.
The witness bounds $c$ satisfy the root inequalities, and all
terminal pieces are visible because at most four remain.

The choices of sets and anchors cost a fixed polynomial. We choose
at most six words at a time. An alignment has $O(r+1)$ columns,
since each step advances a word or joins two classes of a partition
on at most sixty anchors. The advancing words and the new partition
take constantly many bits per step. Thus enumerating alignments
costs $2^{O(r+1)}$ times a polynomial for each tuple of words.
Lemma~\ref{two:bounded} gives the stated running time.
\end{proof}

\subsection{Consequences for sparse graphs}

\begin{corollary}
On every class excluding $K_{t,t}$ as a subgraph for fixed $t$,
the algorithm gives polynomial-time recognition of
twin-width at most two. This includes planar graphs.
\end{corollary}
\begin{proof}
Bergougnoux et al.\ \cite[Theorem 1.2]{sparse} give a computable
bound $b(t)$ on the treewidth of yes-instances in this class.
Use the decomposition algorithm of \cite{tw} with that bound. If
it certifies larger treewidth, return no. Otherwise the supplied
decomposition has width at most $5b(t)+4$ and the preceding
algorithm applies. For planar inputs use $t=3$.
\end{proof}

\paragraph{Remaining thresholds.}
Together, Theorems~\ref{two:main} and~\ref{five:main} leave the
complexity of recognition at thresholds three and four for bounded
treewidth and bounded pathwidth undetermined by these arguments.
In particular, the unrestricted hardness at threshold four
in~\cite{bbd,kk} would settle the latter case only with additional
control of the pathwidth in the reduction.

\clearpage
\phantomsection
\pdfbookmark[1]{References}{references}

\markboth{References}{References}
\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{4pt plus 1pt}
\setlength{\parsep}{0pt}
\raggedright
\bibitem{ahn}
Jungho Ahn, Hugo Jacob, Noleen K\"ohler, Christophe Paul, Amadeus Reinald,
and Sebastian Wiederrecht.
Twin-width one.
In \emph{STACS 2025}, LIPIcs 327, 6:1--6:19, 2025.
\doi{10.4230/LIPIcs.STACS.2025.6}.

\bibitem{stacs}
Jakub Balab\'an, Robert Ganian, and Mathis Rocton.
Computing twin-width parameterized by the feedback edge number.
In \emph{STACS 2024}, LIPIcs 289, 7:1--7:19, 2024.
\doi{10.4230/LIPIcs.STACS.2024.7}.
Numbering follows the full version, \arxiv{2310.08243v1}.

\bibitem{later}
Jakub Balab\'an, Robert Ganian, and Mathis Rocton.
Computing twin-width parameterized by the feedback edge number and vertex integrity.
\emph{SIAM Journal on Discrete Mathematics} 39(4), 2102--2141, 2025.
\doi{10.1137/24M1705329}.
Numbering follows the preprint \emph{Twin-Width Meets Feedback Edges and
Vertex Integrity}, \arxiv{2407.15514v1}.

\bibitem{bbd}
Pierre Berg\'e, \'Edouard Bonnet, and Hugues D\'epr\'es.
Deciding twin-width at most 4 is NP-complete.
In \emph{ICALP 2022}, LIPIcs 229, 18:1--18:20, 2022.
\doi{10.4230/LIPIcs.ICALP.2022.18}.
Full version, \arxiv{2112.08953}.

\bibitem{sparse}
Benjamin Bergougnoux, Jakub Gajarsk\'y, Grzegorz Gu\'spiel,
Petr Hlin\v en\'y, Filip Pokr\'yvka, and Marek Soko\l owski.
Sparse graphs of twin-width 2 have bounded tree-width.
In \emph{ISAAC 2023}, LIPIcs 283, 11:1--11:13, 2023.
\doi{10.4230/LIPIcs.ISAAC.2023.11}.
Full version, \arxiv{2307.01732}.

\bibitem{tw}
Hans L. Bodlaender, P{\aa}l Gr{\o}n{\aa}s Drange, Markus S. Dregi,
Fedor V. Fomin, Daniel Lokshtanov, and Micha\l{} Pilipczuk.
A $c^k n$ 5-approximation algorithm for treewidth.
\emph{SIAM Journal on Computing} 45(2), 317--378, 2016.
\doi{10.1137/130947374}.

\bibitem{bc}
\'Edouard Bonnet and Yeonsu Chang.
Graphs of twin-width at most 2 have bounded mim-width.
Preprint, 2026. \arxiv{2611.39623v1}.

\bibitem{kernels}
\'Edouard Bonnet, Eun Jung Kim, Amadeus Reinald, St\'ephan Thomass\'e,
and R\'emi Watrigant.
Twin-width and polynomial kernels.
\emph{Algorithmica} 84(11), 3300--3337, 2022.
\doi{10.1007/s00453-022-00965-5}.

\bibitem{twwI}
\'Edouard Bonnet, Eun Jung Kim, St\'ephan Thomass\'e, and R\'emi Watrigant.
Twin-width I: Tractable FO model checking.
\emph{Journal of the ACM} 69(1), 3:1--3:46, 2022.
\doi{10.1145/3486655}.

\bibitem{cln}
Maria Chudnovsky, Daniel Lokshtanov, and Eran Nevo.
Forbidden subgraphs of graphs with low bandwidth.
In \emph{STOC 2026}, 19--30, 2026.
\doi{10.1145/3798129.3800723}. Numbering follows \arxiv{2609.01949v1}.

\bibitem{snp}
Thomas Depian, Robert Ganian, Jakob Greilhuber, Marlene Gr\"undel, and Simon Wietheger.
A uniform algorithm for Strict NP on bounded-treedepth graphs.
Preprint, 2026. \arxiv{2610.06561}.

\bibitem{dickson}
Leonard E. Dickson.
Finiteness of the odd perfect and primitive abundant numbers with $n$ distinct prime factors.
\emph{American Journal of Mathematics} 35(4), 413--422, 1913.
\doi{10.2307/2370405}.

\bibitem{gr}
Robert Ganian and Mathis Rocton.
Computing twin-width via treedepth and vertex integrity.
In \emph{STACS 2026}, LIPIcs 364, 42:1--42:20, 2026.
\doi{10.4230/LIPIcs.STACS.2026.42}.

\bibitem{gj}
Michael R. Garey and David S. Johnson.
\emph{Computers and Intractability: A Guide to the Theory of NP-Completeness}.
W.\ H.\ Freeman, 1979.

\bibitem{lax}
GPT-6.2-Astra max (credit as listed by Lax Archive).
Constant-factor hardness for twin-width in graphs of bounded path-width.
Lax Archive, \href{https://laxarchive.org/lax-833301/index.html}{lax-833301},
1 December 2026.
\href{https://laxarchive.org/lax-833301/paper.pdf}{Manuscript}.

\bibitem{mw}
GPT-6.2-Astra max (credit as listed by Lax Archive).
Inapproximability of twin-width and merge-width.
Lax Archive, \href{https://laxarchive.org/lax-552819/index.html}{lax-552819},
12 December 2026.
\href{https://laxarchive.org/lax-552819/paper.pdf}{Manuscript}.

\bibitem{kk}
Tomohiro Koana and Soh Kumabe (contributors).
Twin-width at most four versus any fixed bound.
Hexagon preprint, \href{https://hexagonmath.org/2612.03336v1}{hexagon:2612.03336v1},
17 December 2026.

\bibitem{shuffle}
Manfred K. Warmuth and David Haussler.
On the complexity of iterated shuffle.
\emph{Journal of Computer and System Sciences} 28(3), 345--358, 1984.
\doi{10.1016/0022-0000(84)90018-7}.
\end{thebibliography}
\endgroup
\end{document}